\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[letterpaper,hmargin=1.06in,top=0.97in,bottom=1.06in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,tabularx}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Secant dimensions of Chow-Veronese varieties},
 pdfauthor={Qian Peng and Peiwei Wu},
 pdfsubject={Products of powers of linear forms over the complex numbers},
 pdfkeywords={secant variety, Chow-Veronese variety, nondefectivity, interpolation}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{lemma*}{Lemma}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\sect}[1]{Section~\ref{#1}}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\allowdisplaybreaks[1]

\title{Secant dimensions of Chow--Veronese varieties}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 30, 2026}
\begin{document}
\maketitle

\begin{abstract}
We prove Conjecture~1.1 of Torrance and Vannieuwenhoven on secant
dimensions of Chow--Veronese varieties over $\C$. For a partition
$\lambda$ of $d\ge1$ into $s$ parts, the $r$th secant of the variety
of products $\prod_{i=1}^s L_i^{\lambda_i}$ in $n$ variables has
expected projective dimension
$\min\{r(1+s(n-1)),\binom{n+d-1}{d}\}-1$. In degree at least five
the actual dimension equals this expectation for all $n,r\ge1$.
For quadrics the dimension drops to $h(2n-h+1)/2-1$ when $r\ge2$
and $h=sr<n$. The other defective secants are hypersurfaces in
the cubic and quartic Veronese cases and, for $(2,1)$, at $r=n-1$
in three, four and five variables.

If a factor $x$ has multiplicity at least two, variations of the
other factors are divisible by $x^2$. We place all factors of
selected products in the kernel of a directional derivative.
One differentiation recovers their cofactors. A second measures
the space the other summands leave for them. Coalescing the factors
along a line gives a common tangent limit for fixed degree and
length, yielding the expected dimension for joins involving at
least two distinct such partitions. Cyclic actions give exact
rank tests in character spaces.
\end{abstract}

\section{Introduction}\label{sec:intro}

How many summands $A^2B^2C^2$ does a general sextic in ten variables
require? Two independent rescalings leave the product unchanged,
giving $30-2=28$ parameters per term. A sextic has $5005$ coefficients,
so we need at least $179$ terms. We prove that $179$ suffice and that
a general sum of $178$ such products depends on all $4984$ parameters.

For a partition $\lambda=(\lambda_1,\ldots,\lambda_s)$ of $d$ and
the space $V=\C^n$ of linear forms, let
\[
 X_\lambda=\big\{[L_1^{\lambda_1}\cdots L_s^{\lambda_s}]:
       L_i\in V\setminus\{0\}\big\}\subset\PP(S^dV).
\]
Its $r$th secant variety $\sigma_r(X_\lambda)$ is the Zariski closure of
the union of the spans of $r$ points. The affine cone parametrizes limits
of sums of $r$ such products. Unique factorization gives $\dim X_\lambda=s(n-1)$.
The dimension of the space of forms and the number of parameters per summand are
\[
 N(n,d)=\binom{n+d-1}{d},\qquad q_n(s)=1+s(n-1).
\]

\begin{theorem}\label{thm:main}
For every $n,d,r\ge1$ and every partition $\lambda$ of $d$ of length $s$,
\[
 \dim\sigma_r(X_\lambda)=\min\{r q_n(s),N(n,d)\}-1
\]
except in the cases of Table~\ref{tab:exception}, where the last column
gives the actual dimension.
\end{theorem}

\begin{table}[ht]
\centering
\caption{All defective secants. The parameter $n$ counts variables.}\label{tab:exception}
\begin{tabular}{@{}lll@{}}
\toprule
Partition & Conditions & Projective dimension\\
\midrule
$(2)$ or $(1,1)$ & $r\ge2$, $h=sr<n$ & $h(2n-h+1)/2-1$\\
$(3)$ & $(n,r)=(5,7)$ & $33$\\
$(4)$ & $(n,r)=(3,5),(4,9),(5,14)$ & $13,33,68$, respectively\\
$(2,1)$ & $(n,r)=(3,2),(4,3),(5,4)$ & $8,18,33$, respectively\\
\bottomrule
\end{tabular}
\end{table}

This gives precisely Conjecture~1.1 and Table~1 of Torrance and
Vannieuwenhoven~\cite{TV}. Their projective parameter is $n-1$ here.
For $d\ge5$ the least number of summands for a general form is therefore
$\lceil N(n,d)/q_n(s)\rceil$, since a dense constructible image contains
a nonempty open set. In particular this number depends on the multiplicities
only through their sum and their number.

\subsection{What an ordinary restriction misses}\label{sec:example}

In the sextic example we seek $4984$ independent tangent columns
at order $178$. Reduction modulo a linear form $x$ suggests keeping
$120$ summands general and setting $C=x$ in the other $58$.
The general summands would then have to supply $120\cdot25=3000$
trace dimensions in a space of dimension $3003$.

The next layer imposes a much stronger constraint. The specialized tangent is
\[
 T(x^2A^2B^2)=xA^2B^2V+x^2AB^2V+x^2A^2BV.
\]
Varying $A$ or $B$ gives zero modulo $x^2$. Only nine dimensions
from varying $C$ survive. All columns divisible by
$x^2$ share a space of dimension $N(10,4)=715$. The rank is at most
\[
 \underbrace{120\cdot28}_{\text{general}}
 +\underbrace{58\cdot9}_{\text{modulo }x^2}
 +\underbrace{715}_{x^2 S^4V}=4597=4984-387.
\]
The deficit of $387$ is a consequence of the specialization.
The bound is sharp, as we shall see once we know how to insert
cofactors in a quotient.

Now let a nonzero covector $D$ act by differentiation and choose
the factors of $120$ products generally in $H=\ker D$. Their
variations within $H$ give a trace of rank $3000$. A variation of
$A$ in a direction $Y$ with $DY=1$ gives, up to a scalar, the
column $YAB^2C^2$. Its derivative is the cofactor $AB^2C^2$.
Varying $B$ and $C$ in the same way gives two more cofactors per
product, hence $360$ quintics in $S^5H$ altogether.

How much of $S^5H$ is already occupied? Let $U$ be the span of
the first derivatives of the tangent columns of the $58$ unrestricted
products. The ranks we prove below are $\dim U=1624$ and
$\dim DU=715$. Since $S^5H$ is the kernel of $D$ on quintics,
the intersection $U\cap S^5H$ has dimension $1624-715=909$.
This leaves $1287-909=378$ dimensions for the $360$ cofactors.
The cofactor lemma gives their independence modulo $U$, bringing
the total to $3000+1624+360=4984$.

At order $179$ we keep the $120$ products in $H$, leave $56$
unrestricted and move three blocks transversely to $H$ to supply
the three missing trace dimensions. A cyclic action of order
$59$ certifies independence of the enlarged spaces in the first
image before we add the free cofactors. We give the weights and
justify both rank calculations in \sect{sec:examples}. They apply
to any mixture of $(2,2,2)$, $(4,1,1)$ and $(3,2,1)$, since all
three partitions admit the same collinear tangent limits.

\subsection{Earlier results and scope}\label{sec:prior}

For $\lambda=(d)$ the tangent conditions are the double points
of the Alexander--Hirschowitz theorem~\cite{AH}. The partition $(d-1,1)$
gives the tangential variety of the Veronese. Its exceptional cases
were described by Catalisano, Geramita and Gimigliano~\cite{CGG}, and
Abo and Vannieuwenhoven~\cite[Theorem~1.1]{AV} completed the
classification. For general multiplicities, Catalisano, Chiantini,
Geramita and Oneto~\cite[Theorems~3.1 and~4.1]{CCGO} treated binary
forms and second secants. The ten-variable example illustrates the
difficulty of passing from a few summands to orders close to filling
the ambient space.

At the completely decomposable endpoint $\lambda=(1^d)$, Arrondo
and Bernardi~\cite{AB} formulated the nondefectivity question away
from quadrics. Shin~\cite{Shin} related it to star configurations and
treated low degrees in the plane, where Abo~\cite{Abo} completed the
classification. Torrance reached order $30$ in his
thesis~\cite[Theorem~1.1.7]{TorTh} and order $35$
in~\cite[Theorem~1.4]{Tor}. Torrance and
Vannieuwenhoven~\cite[Theorem~1.2]{TV} treated all split cubics and
all split forms in four variables, with quadrics understood separately.

How close can one come to the filling order for an arbitrary partition?
Let $N=N(n,d)$ and $q=q_n(s)$. The affine cone over $X_\lambda$
is irreducible of dimension $q$ and invariant under $\mathrm{GL}(V)$,
and $S^dV$ is an irreducible $\mathrm{GL}(V)$-module. Thus
Blomenhofer and Casarotti~\cite[Theorem~1.1 and Corollary~3.5]{BC}
give nondefectivity for $r\le N/q-q$ and generic rank at most
$N/q+q$ with respect to $X_\lambda$. Their Theorem~4.7 singles
out the split case. These bounds leave an interval around $N/q$.
Outside the classical exceptions it suffices to prove independence at
$\lfloor N/q\rfloor$ and spanning at $\lceil N/q\rceil$. When $q$
divides $N$, the two assertions amount to the same square rank test.

Our companion paper~\cite{PW} treats the split endpoint by restricting
along a simple factor. We include its argument and finite calculations
here. For a partition such as $(2,2,2)$ there is no simple factor,
and the loss of $387$ dimensions in the example shows what can go
wrong with restriction through a repeated one.

Passing through a tensor product raises a different difficulty.
For two factors the Segre--Veronese embedding takes values in
$\PP(S^aV\otimes S^bV)$, whereas our
parametrization uses multiplication into $S^{a+b}V$. Even when
$a=b=1$, multiplication kills $\bigwedge^2 V$. A dimension statement
in the tensor product gives no general control of that kernel on
sums of tangents. See Bernardi, Carlini, Catalisano, Gimigliano and
Oneto~\cite{BCCGO} for the tensor setting. For the different projection
arising from powers of arbitrary forms, Le~\cite{Le} uses cubes of
ternary quadrics to disprove Propositions~2.15 and~2.16 of Casarotti
and Postinghel~\cite{CP} as stated. We use neither transfer proposition
and compute the images and kernels in the symmetric algebra.

\subsection{Why two derivatives enter the proof}

Terracini's lemma reduces the problem to computing the dimension
of a sum of tangent spaces. As in the sextic example, the first
derivative image $U$ of the unrestricted tangents occupies
$\dim U-\dim DU$ dimensions of $S^{d-1}H$. The cofactor lemma
lets us add the cofactors of the products chosen generally in $H$
until either we exhaust them or we fill the quotient of $S^{d-1}H$
by $U\cap S^{d-1}H$. In the latter case the enlarged image has
dimension $\dim S^{d-1}H+\dim DU$. Thus we need bounds for both
derivative images. Ordinary tangent ranks in lower degree would
leave a gap, since a tangent there need not be the image of a
tangent in the original degree.

In three variables repeated differentiation along $D$ simply
truncates a triangular array of coefficients in suitable coordinates,
up to nonzero row scalings. Our interpolation argument works on
every such triangle. In four variables we choose the hyperplanes
in a pencil so that on each new trace the old derivatives all act
in the same direction. This brings us back to the ternary calculation.
Once the number of variables is large enough, we can pass to the next
dimension by inserting the missing spaces one at a time.

Near the critical orders there may be too little room for this last
argument. For split forms, the mixed quartic and products with one
square, we can exploit a simple factor to adjust the trace. In other
cases we need several limiting lines with prescribed points in one
hyperplane. A cyclic action supplies the incidences and separates
the rank calculation into character spaces. The common limits also yield
the join formula of Corollary~\ref{cor:joins} for lists of common
degree and length with at least two distinct partitions.

The interpolation results we use from the literature are those of
Alexander--Hirschowitz, Abo--Vannieuwenhoven and Torrance--Vannieuwenhoven.
We prove the insertion estimates, the split induction and the bounds
on the infinite ranges here. The accompanying program checks the
finite calculations summarized in \sect{sec:coverage}.

\section{Tangent spaces and the published base cases}\label{sec:classical}

For a fixed partition, independence of general tangent spaces passes
to smaller collections, and spanning passes to larger ones. Thus the
two orders in the example have counterparts in every degree and
dimension. We first make this reduction precise.

\subsection{The differential and the critical orders}

Let $R_d=S^dV$. From here on ranks are affine dimensions, so the
projective dimension is one less. A general choice means a choice in
a nonempty Zariski open subset of the relevant irreducible parameter
space. For $F=\prod_i L_i^{\lambda_i}$ define
\[
 C(F)=\langle F/L_i:1\le i\le s\rangle,\qquad T(F)=V C(F).
\]
We call $C(F)$ the cofactor space and $T(F)$ an ordinary tangent
block. Under the duality with forms on $V$, annihilating $L^e$ means
vanishing at $[L]$, and annihilating $L^{e-1}V$ means vanishing there
to order at least two. Accordingly we call these subspaces a simple
point and a double point, respectively, in degree $e$.

The \emph{charge} of a block is the number of dimensions assigned to
it before forming the sum. For example, in the cubic case
$(n,r)=(5,7)$ of Table~\ref{tab:exception}, seven double points
have total charge 35, although their general sum has dimension 34.

\begin{lemma}\label{lem:critical}
For general $F_1,\ldots,F_r$ of type $\lambda$ the affine secant
dimension is $\dim\sum_j T(F_j)$. Each block has dimension $q_n(s)$.
Writing $N=N(n,d)$ and $q=q_n(s)$, maximal rank at
$\lfloor N/q\rfloor$ and $\lceil N/q\rceil$ implies maximal rank at
all orders.
\end{lemma}
\begin{proof}
This is the differential form of Terracini's lemma~\cite{Ter}.
The sum map absorbs an arbitrary scalar in each term by rescaling
one factor. In characteristic zero its generic differential rank is
the dimension of the closure of its image. The scalar $\lambda_i$
in each summand of the differential is invertible. If $n\ge2$, cancel
$\prod_i L_i^{\lambda_i-1}$ in any linear syzygy among the cofactors
and reduce modulo each $L_i$. Each multiplier is proportional to
its own $L_i$, and the resulting scalars sum to zero. The block
therefore has dimension $ns-(s-1)$. For $n=1$ it has dimension one.
The upper bound is $\min(N,rq)$. Independence passes to sublists
and spanning to larger lists.
\end{proof}

\subsection{Small parameters and two parts}

For $n=1$ the affine answer is one, and $d=1$ gives the full space.
In two variables the cofactors after cancellation span the binary
space of degree $s-1$, by evaluation at their roots. As the factors
coalesce at $L$, the tangent spaces tend to $L^{d-s}S^sV$ in the
Grassmannian. The annihilator of a sum of these limits at distinct
points consists of binary forms vanishing to order $s+1$ at each
point. Divisibility by the product of the corresponding powers gives
the expected rank by Hermite interpolation.

For quadrics put $h=\min(n,sr)$. A square has symmetric rank one,
and a product of two linear forms has rank at most two. Conversely,
diagonalization and pairing squares over $\C$ give every symmetric
form of rank at most $h$. The rank-$h$ stratum has dimension
$h(n-h)+\binom{h+1}{2}$, by choosing a support and a nonsingular
symmetric form on it. Comparison with $\min(N,rq)$ gives exactly
the first row of Table~\ref{tab:exception}.

For one part and $d\ge3$, Alexander--Hirschowitz~\cite{AH}
gives the expected dimension except at
\[
 (n,d,r)=(5,3,7),(3,4,5),(4,4,9),(5,4,14),
\]
where the affine answer is $N-1$. In the quartic cases
$(3,5),(4,9),(5,14)$ one can see the obstruction by squaring a
nonzero quadric through the points. Such a quadric exists by dimension
count, and its square annihilates every double point in the list.
See also Brambilla and Ottaviani~\cite[Theorem~1.1]{BO}.

\begin{proposition}\label{prop:two}
Every two-part partition of degree $d\ge4$ has maximal rank in
every order. For $d=3$ the only two-part defects are those of
Table~\ref{tab:exception}.
\end{proposition}
\begin{proof}
The two factors can coalesce without any loss of tangent dimension
if we retain the line along which they approach one another.
The case $n=1$ is already settled. For $n\ge2$ and $a+b=d$ the
tangent at $L^aM^b$ is $L^{a-1}M^{b-1}\langle L,M\rangle V$.
With $M=L+tB$ the plane has fixed basis $L,B$, so the limit
$L^{d-2}\langle L,B\rangle V$ retains all $2n-1$ dimensions and
is the tangent of type $(d-1,1)$. Since the limits in different
summands are independent choices, a nonzero minor for these limiting
spaces gives a nonzero minor generically. For $d\ge4$ the result
follows from Abo and Vannieuwenhoven~\cite[Theorem~1.1]{AV}. For $d=3$ the original
partition is already $(2,1)$. The same theorem gives the exceptional
orders $r=n-1$ for $n=3,4,5$.

We can also see the exceptional ranks directly. For $k=n-1$ we
may take the repeated factors to be $x_1,\ldots,x_k$.
The squares times $V$ span $kn$ monomials. In the quotient write
the other factors as $y+\sum_{j\ne i}a_{ij}x_j$, with $y=x_n$.
The $k$ columns with multiplier $y$ have distinct pivots $x_i y^2$.
For every pair $i<j$ the two columns with pivot $x_ix_jy$ leave
one difference
\[
 \sum_{\ell\ne i,j}(a_{i\ell}-a_{j\ell})x_ix_jx_\ell .
\]
These differences span the squarefree cubics in the $x_i$ for
$k=2,3,4$. For $k=2$ there are none, and for $k=3$ one nonzero
difference suffices. For $k=4$ take $a_{12}=a_{23}=a_{34}=a_{41}=1$
and all other entries zero. The four consecutive pairs give the four
distinct monomials up to sign. The ranks are thus
$kn+k+\binom{k}{2}+\binom{k}{3}=9,19,34$, respectively.
\end{proof}

Finally, for $\lambda=(1^d)$ we use Torrance and
Vannieuwenhoven~\cite[Theorem~1.2]{TV} for $d=3$ in arbitrary
dimension and for $n=4$ in arbitrary degree. The remaining split
induction is given in \sect{sec:split}.

\section{Interpolation in three variables}\label{sec:plane}

The ternary case will also be needed after several differentiations.
We work with the coefficients of the forms so that the same argument
will apply when some of the coefficients have been discarded.

\begin{theorem}\label{thm:plane}
Let $d\ge s\ge3$ and $\dim V=3$. For every $r\ge1$ a sum of $r$
general tangent blocks has dimension $\min(N(3,d),r(2s+1))$.
The partition may vary from block to block, provided the length and
degree are fixed.
\end{theorem}

We shall account for one tangent at a time by removing a set of
monomials from a triangle. The main point is to arrange that the
remaining monomials can be brought back into a shape to which the
same argument applies.

A diagram is a finite lower set $A$ of nonnegative pairs $(i,j)$
with $i+j\le d$. In the coefficient matrix the row indexed by
$(i,j)$ extracts the coefficient of $X_0^{d-i-j}X_1^iX_2^j$.
We draw the diagram in the chart $x=X_1/X_0,y=X_2/X_0$ and list
its horizontal row lengths in decreasing order, allowing ties,
starting at $j=0$.

\subsection{A rank test on lower diagrams}

With $L_k=1+u_k x+v_k y$ in this chart, the tangent is generated by $F$ together with $xF/L_k,yF/L_k$ for all $k$.
On a lower diagram division by $F$ is an invertible triangular operation
since $F(0)=1$. The first column becomes the constant. On each remaining
row of degree $h=i+j>0$ the other entries are
\[
 (-1)^{h-1}\frac{(h-1)!}{i!j!}\,
 \big(i u_k^{i-1}v_k^j,\ j u_k^i v_k^{j-1}\big).
\]
We interpret an entry with zero numerator as zero. Row and column
scalings then give the pair $(i,j)u_k^i v_k^j$ at the $k$th point.
The division by the unit was made on a lower set for one tangent
at a time. There is no requirement of a common divisor for different
summands.

\begin{lemma}\label{lem:rays}
For $2s$ distinct nonzero exponent pairs the last matrix has generic
rank $2s$ precisely when no ray from the origin contains more than $s$
pairs.
\end{lemma}
\begin{proof}
Necessity follows by proportionality in each point block. To
prove sufficiency, if one ray contains $s$ pairs, make a fixed change
of the two columns at each point so that the second vanishes on that
ray. The two diagonal blocks are square monomial evaluation matrices
times nonzero row scalars. Each determinant is nonzero by polynomial
independence, hence so is their product. Otherwise order the exponents by
distinct real linear weights. The largest pair of independent rows in
total weight is unique. It consists of the largest row and the largest
one off its ray. Indeed any independent pair omitting the largest row
can have one member replaced by that row with strict gain. Expand the
determinant in the first two columns. The unique maximum gives a
nonzero coefficient times the smaller determinant, since its two rows
have nonzero determinant and the remaining ray counts are at most
$s-1$. Induction finishes the proof, with the empty determinant equal to one.
\end{proof}

By Lemma~\ref{lem:rays}, any lower diagram of $2s+1$ cells in the square
$[0,s]^2$ is filled by a single general tangent. This also holds for
smaller lower diagrams in that square. For the latter assertion extend
the nonzero pairs to $2s$ distinct pairs in the square, which still has
at most $s$ points on each ray, and use row independence of the gradient
matrix. The added pairs need not occur as coefficient rows in degree $d$.

\subsection{Two permissible operations}

To remove the contribution of one tangent, we first degenerate its
restriction to $A$ to a coordinate space. Positive weights on $x,y$,
perturbed slightly to break ties, order the rows. We choose pivots
in increasing weight order and reduce the columns at these pivots.
On scaling the variables by the corresponding powers of a parameter,
each normalized column tends to its pivot vector, since its other
entries occur only in later nonpivot rows. Thus we may \emph{delete}
the pivot rows and test the other tangents on the complement.
A block minor gives the sum of the two ranks as a lower bound.

In particular a
lower initial segment of $2s+1$ rows in the square works. In forming that
segment one may skip all $x^i$, $i>s$. The first $s+1$ pure $x$ rows
already have rank $s+1$ by the univariate Vandermonde calculation, and
on the entire axis only the radial and $s$ horizontal columns are visible.
Every skipped row is dependent on earlier rows. No division by a unit
on a skew complement is needed.

We first close the gaps in each horizontal row of the complement.
This \emph{compression} moves the occupied positions to consecutive
positions starting at zero. The general rank on the original
diagram is at least the rank after this operation.
Indeed the single shear $X_0\mapsto X_0+cX_1$
sends a coefficient functional at $(i,j)$ into the span of those at
$(k,j)$ for $k\le i$, with coefficients
$\binom{d-j-k}{i-k}c^{i-k}$. At $c=1$ the minor on the first $h$
positions for $h$ distinct $i$'s is nonzero. After row and column
rescalings it is evaluation of the falling factorials of orders
$0,\ldots,h-1$ at those $i$'s. Scaling $X_1$ toward zero on the
functional side therefore retains exactly the first $h$ positions in
the limit. This change is common to the remaining tangents, whose
parameters can absorb any invertible linear change before passing to
the limit. Vertical compression follows by exchanging variables.
Horizontal then vertical compression sorts the surviving row lengths
in decreasing order. All compressed diagrams stay in the degree triangle.

\subsection{Reducing the triangle to a strip}

Let $D=d+1$, $q=2s+1$. Starting with the triangle of lengths
$D,D-1,\ldots,1$, we first reduce its width, keeping the height
unchanged. As long as the largest length exceeds $s+1$, we can
remove a full tangent from the two longest rows by deleting
$(s+1,s)$ and compressing. This amounts to giving $y$ weight larger
than the whole range of weights on $x$ and skipping the excess
pure $x$ rows.

To see why a second row is always available, suppose the largest
length is $k\ge s+2$. The second length is at least $k-1$.
Indeed, in descending order of processed
lengths the original $k-1$ is still available when the last $k$ needs
a partner. Newly generated lengths are strictly smaller than both
processed lengths. This proves the assertion inductively and both
lengths stay positive. Thus the height remains $D$.

To see how much of the strip survives, count each row again whenever
it returns to the two longest rows. Let $F(z)$ be zero for $z\le0$.
For $z=D-k+1$ and $k\ge s+2$, we count all visits of length at least
$k$ in descending order, including revisits. An odd visit subtracts $s+1$,
an even one subtracts $s$. Every original length at least $k$ contributes
once. Revisits come from odd visits at least $k+s+1$ and even visits
at least $k+s$. Thus
\[
 F(z)=z+\lceil F(z-s-1)/2\rceil+\lfloor F(z-s)/2\rfloor .
\]
There are $p=\lceil F(D-s-1)/2\rceil$ deletions. The strip area
$M=D(D+1)/2-pq$ satisfies $M\ge2D-2$.

For the last inequality put $B=s+8/5$. We claim
$qF(z)\le(z+B/2)^2$ for all integers $z$. This holds for $z\le0$.
For $z>0$ the two roundings together add at most $q/2$ to the
bound on $qF(z)$. Substituting the inductive bounds gives
\[
 \begin{aligned}
 qF(z)&\le qz+\tfrac12(z-s-1+B/2)^2+\tfrac12(z-s+B/2)^2+q/2\\
      &=(z+B/2)^2-\tfrac12\bigl(qB-(s+1)^2-s^2-q\bigr)\\
      &=(z+B/2)^2-(s-2)/10\le(z+B/2)^2 .
 \end{aligned}
\]
With $h=s/2+1/5$ this yields
$2M\ge D(D+1)-(D-h)^2-q$. It suffices that
$(2h-3)D-h^2-q+4\ge0$. For $D\ge15$ substitute $D=\max(15,s+1)$
since the coefficient is positive. On $3\le s\le14$ the resulting
quadratic is concave with positive endpoint values. For $s\ge14$
the quadratic at $D=s+1$ is positive and increasing. The cases
$s+1\le D<15$ are checked by the exact recurrence in \code{check\_plane}.

\subsection{Balancing the other direction}

The area bound now gives control in the other direction.
After transposition the height is at most $s+1$, and the largest
length $a$, formerly the height, satisfies $2a\le M+2$.
As long as $a>s+1$, let the lengths be $a,b,c,\ldots$, with
missing lengths zero. To preserve the area bound whenever another
step is needed, we use the cutoff and the excess of the third row
\[
 L=\max\{s+1,\lfloor(M-2s)/2\rfloor\},\qquad t=\max(0,c-L).
\]
We shall leave each row of length at most $L$. This suffices for
the next step, since the new area is $M-q$ and $2\lfloor(M-2s)/2\rfloor
\le M-q+1$.

If $t=0$, take $s+1$ from the first row and the first $s$ cells in
the remaining rows in row order. There are enough since
$M-a\ge a-2\ge s$. The first remainder is at most $L$, the second
is at most $\max(0,b-s)\le L$, and the others were already short.
This is a valid weighted deletion as in the preceding subsection.

If $t>0$, then
\[
 3t+(a-c)+(b-c)+\sum_{j\ge3}a_j=M-3L\le 2s+1-L\le s .
\]
Here $a_j$ denotes the length in row $j$ starting with $a_0=a$.
The third row now needs to lose its excess, so we reserve that many
of the cells that would have been taken from the second row.
The deletion has lengths $(s+1,s-t,t)$. By the displayed inequality
all remaining lengths are at most $L$, including the untouched
fourth and later rows. The selected cells come first for weights $4$ and
$4(s-2t)+1$, after skipping excess horizontal powers. Indeed the last
selected weight is the maximum of $4s$, $4(s-t-1)+4(s-2t)+1$ and
$4(t-1)+2(4(s-2t)+1)$. It is strictly below each first omitted
weight in rows one, two and three since $3t\le s$. The selected
diagram lies in the square and the rank test applies.

After compression the height never increases. Once both sides are
at most $s+1$, delete the first $q$ cells in row order and compress
as long as possible. A last nonempty remainder is filled by one
more tangent. Each deletion uses exactly one summand and exactly
$q$ rows. Thus the two critical ranks are both attained. This proves Theorem~\ref{thm:plane}.

\begin{corollary}\label{cor:ternary}
Under the hypotheses of Theorem~\ref{thm:plane}, fix a nonzero
directional derivative $D$. For general blocks chosen after $D$,
the sum of their images under $D^{d-e}$ has dimension
$\min\{N(3,e),r(2s+1)\}$ for $0\le e\le d$.
\end{corollary}
\begin{proof}
In coordinates with the derivative along $X_0$, its $(d-e)$th
iterate keeps precisely the degree-$e$ triangle, up to nonzero row
scalings. We can therefore work on the degree-$e$ triangle inside
the degree-$d$ coefficient array. For $s\le e\le d$ the preceding
proof applies unchanged, since the shear calculation uses $d$ and
the row counts use only $e$. If $e<s$ the entire triangle fits in
the square, so successive deletions of $2s+1$ cells in row order,
followed by the last remainder, suffice.
\end{proof}

\section{Specialization into a derivative kernel}\label{sec:derivative}

The stability of the ternary calculation under truncation matters
when we take a trace after differentiating. To see which spaces arise,
let $H=\ker D$ be a hyperplane of linear forms and let the covector
$D$ act by differentiation on symmetric powers. Its kernel in degree
$e$ is $S^e H$, and $D:R_e\to R_{e-1}$ is onto. We count the columns
in this kernel as the trace and measure the remaining contribution
by differentiation. This construction works even if all parts exceed one.

\subsection{Cofactors in a fixed quotient}

The summands left general may already occupy part of the space
available for the new cofactors. We can fix their contribution
first and then ask for the rank of the cofactors in the quotient. For distinct
factors this is Lemma~2.1 of the archived text of~\cite{PW}. We give
the argument for positive multiplicities and labelled sublists, as
in Lemma~2.1 of the revised text.

\begin{lemma}\label{lem:cofactor}
For every fixed quotient of $S^{d-1}V$, the image of a general $C(F)$
has dimension the smaller of $s$ and the dimension of the quotient.
The analogous assertion holds for any sublist of the labelled
cofactors, with $s$ replaced by the size of the sublist.
\end{lemma}
\begin{proof}
An arbitrary quotient need not come with a convenient set of
coefficient functionals. We first degenerate a subspace of its dual
to a lower set of monomials. Division by a common unit will then
reduce the problem to evaluation at general points.

For a set $I$ of labels and a quotient $Q$, let $k=\min(|I|,\dim Q)$.
There is nothing to prove for $k=0$. Via the dual inclusion
$Q^*\subseteq(S^{d-1}V)^*$, polarization identifies $k$ independent
functionals $\varphi$ on $Q$ with independent polynomials
$P\mapsto\varphi(P^{d-1})$ on $V$. We dehomogenize, translate the
variables by an indeterminate vector $c$ and order monomials by positive
integral weights separating all exponents in range. Let $A_\alpha$ be
the coefficient column at exponent $\alpha$ in the translated forms.

The pivot exponents form a lower set. Indeed, a nonpivot column
$A_\alpha$ is a linear combination of earlier columns over $\C(c)$.
Differentiating this identity in $c_i$ gives a dependence for
$A_{\alpha+e_i}$ whenever it is in range.
Since $\partial_i A_\beta=(\beta_i+1)A_{\beta+e_i}$, all terms on
the right are earlier than $\alpha+e_i$, taking out-of-range columns
as zero. Thus nonpivots are upward closed. For a general complex
translation these same pivots persist. Row reduction followed by
weight scaling then gives the corresponding monomials in the limit.
These operations are changes of basis and common
linear changes of input coordinates before the limit. The multinomial
normalizations in polarization are nonzero row scalings.

On this lower set, in the affine chart $L_i=1+u_i\cdot z$, division
of each column indexed by $I$ by the common unit $\prod L_i^{\lambda_i}$
is an invertible triangular operation.
The remaining entries are the coefficients of $1/(1+u_i\cdot z)$.
Up to nonzero row constants they evaluate the distinct pivot monomials
at the $|I|$ general points $u_i$ with $i\in I$. Their evaluation
matrix has rank $k$ by linear independence of the monomials.
The limiting minor proves the claim by openness. This applies in
particular to any fixed surjective linear map.
\end{proof}

We can now explain why the upper bound for the ordinary restriction
in \sect{sec:example} is attained. Using the nine-variable case
proved below, we obtain $3000$ independent trace columns. The next
layer, $(x)/(x^2)$ in degree six, is a copy of the nine-variable
quintics. The $58$ specialized blocks contribute $522$ dimensions
there, as one sees by setting $B=A$ in this layer and applying
Alexander--Hirschowitz~\cite{AH}. The $120$ remaining blocks each
supply three cofactors. By Lemma~\ref{lem:cofactor} these are independent
modulo the $522$ columns, since $522+360\le N(9,5)=1287$.
Inside $(x^2)$, division by $x^2$ leaves a space containing the
$58$ tangents of type $(2,2)$, which span by Proposition~\ref{prop:two}.
These open conditions hold simultaneously. The three layers therefore
contribute $3000+882+715=4597$ dimensions.

\subsection{Two successive derivative images}

Returning to the derivative construction, the first differentiation
measures the contribution outside $S^eH$. The cofactors we wish to
insert all lie in $S^{e-1}H$, so the quotient in the lemma is by
the intersection of the first image with $S^{e-1}H$.

Let $U$ be the span in degree $e-1$ before inserting a list of $f$
free cofactor blocks lying in $S^{e-1}H$. If $\dim U\ge r_1$ and
$\dim DU\ge r_2$, the enlarged span has dimension at least
\begin{equation}\label{eq:free}
 \min\{r_1+sf,\ N(n-1,e-1)+r_2\}.
\end{equation}
Indeed, for $K=S^{e-1}H$ we have $\dim(U\cap K)=\dim U-\dim DU$.
Applying Lemma~\ref{lem:cofactor} successively in the quotient
of $K$ by the space already occupied gives total dimension
\[
 \dim U+\min\{sf,\dim K-\dim(U\cap K)\}
 =\min\{\dim U+sf,\dim K+\dim DU\}.
\]
Both entries on the right increase with the respective ranks.
Thus separate lower bounds on the two images suffice, even if they
come from different specializations.

To iterate this argument, we must allow a block in degree $e$ to
be the image of an original tangent of degree $d$ under a fixed
product $P$ of $d-e$ covectors. If none restricts to zero on $H$,
placing all the factors in $H$ gives $P T_H(F)$ in the kernel and
$P C_H(F)$ in the first image. The latter follows by applying $DP$
to $xC_H(F)$
where $Dx=1$. Differentiations commute and a product of nonzero
directional derivatives is onto in the relevant degrees. The two
assertions about the same factors may be proved on different special
fibres. They are open conditions on one irreducible space of choices.
Throughout, intersections of finitely many nonempty open sets are taken
only with the indicated common parameters retained.

\subsection{Collinear limits and moving blocks}

A trace made solely of ordinary tangents may fall a few dimensions
short. To vary its dimension more finely, we return to the two-factor
limit of Proposition~\ref{prop:two}. When several factors coalesce
along a line, the limiting tangent space depends only on the point
of collision and the line once degree and length are fixed. We use
the notation
\[
 J_l(L,A;e)=L^{e-l} S^{l-1}\langle L,A\rangle V\quad(1\le l\le e),
 \qquad J_0=\langle L^e\rangle .
\]
A negative index denotes the zero space. A block of length $s$ specializes to
$J_s(L,A;d)$ by placing its factors at $L+c_i t A$ with distinct $c_i$.
After cancellation the binary cofactors span the full binary power,
so taking the limit keeps dimension $q_n(s)$. For $DL=0$, $DA=1$,
$J_l$ has layers $A^j L^{e-1-j}H$ for $0\le j<l$ and one column
$A^l L^{e-l}$. For $l>0$ the trace in the kernel is the double point
$L^{e-1}H$ of dimension $m=n-1$, while for $l=0$ it is a single
column. The first and second images of the block are $J_{l-1}$
and $J_{l-2}$, respectively.
For a covector that does not kill $L$, differentiation sends $J_l$
onto $J_l$ in the next degree whenever the latter has degree at least
$l$. This follows by taking all complementary coordinates in the kernel
of the covector and inspecting the monomials.

Even a double point may contribute too much to the trace. Moving
the support transversely lets us retain just a simple point, while
moving a line initially in the hyperplane gives a binary jet.
The table records the choices for a first cut in degree $d\ge s+1$,
with $p=q_m(s)$ and $q=q_n(s)$. All charges are vector dimensions.

\begin{center}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}cllll@{}}
\toprule
Count & Position & Trace & First image & Second image\\
\midrule
$f$ & All factors in $H$ & $T_H(F)$ & $s$ free columns & $0$\\
$a$ & Unrestricted & None needed & $DT$ & $D^2T$\\
$u$ & Transverse $J_s$ & $L^{d-1}H$ & $J_{s-1}$ & $J_{s-2}$\\
$v$ & Moving transverse & $\langle L^d\rangle$ & Hyperplane in $J_s$ & Contains $J_{s-2}$\\
$h$ & Moving in $H$ & Binary jet & $J_s$ inside $H$ & $0$\\
\bottomrule
\end{tabular*}
\end{center}
The trace charges in order are $p,0,m,1,s$. A binary jet means the
span of $L^{d-j}B^j$ for $0\le j<s$. Initially we take $h\le1$ for
the pencil of subsequent cuts. The argument here allows any number
of horizontal motions, as needed in \sect{sec:combine}.

For the last two rows we need to recover in the first image the
directions relinquished in the trace. We arrange for the two motions to give
their first corrections at the same order, so that we can perform
the cancellation for both at once.

For the transverse motion consider $J_s(L+tA,A;d)$ with $DL=0$,
$DA=1$. Expanding with $L=(L+tA)-tA$ and truncating through order
$s$ gives an available column equal to $L^d+O(t^{s+1})$. For each
$B$ in a basis complementing $L$ in $H$, truncation through $s-1$
in $L^{d-1}B$ gives
\[
 L^{d-1}B-(-1)^s\binom{d-1}{s}t^s A^s L^{d-1-s}B+O(t^{s+1}).
\]
The sign is the negative of the first omitted Taylor term.
The ordinary columns with positive powers of $A$ still give
$J_{s-1}$ upon differentiation at zero. Differentiating the order-$s$
corrections adds $m-1$ directions and yields the indicated hyperplane
of $J_s$ in degree $d-1$.

For the horizontal motion let $L,B\in H$ be independent and $Dx=1$.
To match the transverse correction, the plane spanned by
$L'=L+t^s x$ and $B$ moves at order $s$. The $s$ combinations
\[
 (L')^{d-j}B^j-(d-j)t^s x(L')^{d-j-1}B^j
 = L^{d-j}B^j+O(t^{2s}),\qquad 0\le j<s,
\]
provide the trace jet. The $x$ columns themselves differentiate to
$L^{d-1-j}B^j$. The remaining horizontal columns can be taken as
$(L')^{d-s}B^s$ and $(L')^{d-1-j}B^j C$ for $0\le j<s$ and $C$ in a
complement to $L,B$ in $H$. Their order-$s$ terms after application
of $D$ give the complementary columns of $J_s(L,B;d-1)$ inside $H$.
All the coefficients $d-s,d-1-j$ used here are positive.

The same cancellation works for all motions at once. Every retained
trace column agrees with its constant term modulo $t^{s+1}$, since
$2s\ge s+1$. If their rank at zero is $t_0$, we complete a maximal
independent sublist there to a basis of $S^dH$ with $N(m,d)-t_0$
fixed columns. Subtracting combinations of these basis lifts from
the remaining moving columns kills their constant terms in the
kernel without changing their order-$s$ corrections. Division
by $t^s$ now recovers those corrections in the limit. Stationary
columns for the first image require no cancellation.

Taking the limit and deducting the number of auxiliary columns
gives the lower bound
\begin{equation}\label{eq:cut}
 t_0+\min\{r_1+sf,\ N(m,d-1)+r_2\}.
\end{equation}
Here $r_1$ is a lower bound for the first image before the free
cofactors are inserted. We may obtain it by enlarging all moving
blocks to $J_s$ and subtracting $v+sh$ from the resulting bound.
For $r_2$ we use the indicated second-image subspaces directly.
Each rank condition is the nonvanishing of a minor on the same
space of support and direction data. In particular the horizontal
direction, when present, must be realizable in $H$.

\section{Four variables}\label{sec:four}

The cut in \eqref{eq:cut} leaves two images to estimate. A second cut will
bring us back to the ternary theorem provided all the preceding
derivatives act in the same direction on the new trace. In four
variables we can arrange this by choosing the hyperplanes in a
pencil.

\begin{theorem}\label{thm:four}
In four variables the expected dimension holds for every
$d>s\ge3$ and every $r\ge1$.
\end{theorem}

The first cut leaves the same number of unrestricted tangents in
both images. Their ambient dimensions differ, so a count that gives
independence in the first image may leave the second just short of
spanning. We shall bound the rank as a function of that count,
keeping track of the possible shortfall near the critical orders.

\subsection{A common line in the subsequent cuts}

For either image in \eqref{eq:cut} we may specialize the supports
of all the $J$ blocks to general points of a fixed two-dimensional
vector space $K\subset H$. We impose this condition only when testing
the images. The pencil consists of the covectors annihilating $K$.
Each new hyperplane through $K$ is chosen distinct from the preceding
kernels and transverse to the indicated directions of the $J$ blocks.
On the new hyperplane the preceding covectors are nonzero and
have a common kernel of codimension one, so their restrictions
are \emph{proportional}. Corollary~\ref{cor:ternary} therefore
applies to the unrestricted tangents on the new trace. If the first
cut used a horizontal motion, one direction must lie in the original
$H$. Later cuts can avoid it, and the direct tests below allow
one such direction.

At any stage we need only distinguish the unrestricted blocks from
the ones whose supporting lines have been prescribed. A state in degree
$e$ consists of $a$ unrestricted projected blocks and the list
$\mathcal L$ of lengths of the $J$ blocks, all at most $e$. We denote
the trace and ambient dimensions, the two ordinary charges, and the
prescribed and total charges, respectively, by
\[
 M_e=N(3,e),\quad N_e=N(4,e),\quad p=2s+1,\quad q=3s+1,
 \quad w=\sum_{l\in\mathcal L}(3l+1),\quad C=aq+w.
\]
When $f$ of the $a$ blocks are placed in the new hyperplane, the
prescribed blocks contribute points on the projective line of $K$.
A positive length gives a double point in the trace and a zero
length gives a simple point. For $j=1,2$ the corresponding derivative
image has degree $e-j$, with $a-f$ unrestricted blocks and lengths
$l-j$ after negative entries are omitted. We call these two smaller
problems the children of the cut. In negative degrees the space of
forms is the zero space and all corresponding dimension counts
are zero. In degree zero a single nonzero column spans the constants.

If the two children have rank bounds $r_1,r_2$ and the trace has
rank at least $t_0$, the resulting lower bound is
\begin{equation}\label{eq:recur}
 t_0+\min(r_1+sf,M_{e-1}+r_2).
\end{equation}
Each child estimate holds for any fixed preceding covectors in
the pencil, including repetitions. The original factors of the
fresh blocks placed on the hyperplane are unrestricted there, so
\eqref{eq:free} applies at this step. The iteration thus keeps the
derivatives already taken on every unrestricted tangent.

\subsection{Tests for the trace and the prescribed blocks}

We need two elementary interpolation arguments. The first measures
what the prescribed points leave for ordinary tangents on a trace.
The second deals with a list of prescribed lines alone.

For $b$ double and $v_0$ simple points on the line at infinity with
$2b+v_0\le e+1$, the top two degree layers of the affine triangle
receive lengths $2b+v_0$ and $b$. Indeed on the line one has binary
Hermite interpolation, and normal derivatives supply the lower layer.
As the distinct points coalesce toward the $x$ coordinate on the line,
the limits are the binary initial segments, as follows either by
Vandermonde interpolation or by taking the annihilator divisible by
the product of linear factors with the prescribed multiplicities.
Deleting those monomials leaves rows of lengths
\[
 e+1-j-[j<2b+v_0]-[j<b],\qquad 0\le j\le e.
\]
The residual row scalings from a repeated derivative do not change
the deleted coordinate space. If the ternary algorithm succeeds,
the trace rank is $\min(M_e,fp+3b+v_0)$. One may discard prescribed
points when only a lower bound is required.

On the initial, unprojected ternary trace we may put the $u$ double
points on an affine coordinate line. Provided $2u\le d+1$,
coalescence removes lengths $(2u,u)$ from the first two rows.
If $h=1$, we also need $s$ cells in the first row after compression
for the binary jet. The two deletions can be made successively
because the points and the jet vary independently. If the required
deletions fit and the ternary argument succeeds on the remaining diagram,
the trace rank is $\min(M_d,fp+3u+hs+v)$. Here the $v$ general
simple columns contribute up to the remaining dimension, since
pure powers span. Both trace tests are implemented in \code{planar\_aux}.

The strip estimate of \sect{sec:plane} proves that the remaining
diagram admits the required deletions in the following two cases.
On the line at infinity we assume $2b+v_0\le e+1$, $e\ge40$
and $3(b+v_0)\le s+9$. On the initial trace we assume
$e=d\ge100$, $3u\le s$, $d\ge s+1$ and $h\le1$.

If the diagram side $D=e+1$ is at most $s+1$, the square test suffices.
Otherwise the modified row list is componentwise bounded by the full
triangle. The number of ordinary $(s+1,s)$ deletions cannot increase,
since subtracting these fixed lengths and sorting is monotone.
In the first test the positive lengths start at one with no gaps,
so a partner of length at least $s$ is available whenever required.
In the second test the lengths $1,\ldots,D-3$ are untouched initially.
If $D\ge s+3$ this includes $s$, which can be used as partner only on
the last step with a large row. If $D=s+2$, either the two largest
lengths are unchanged, or all lengths are already at most $s+1$.
The jet deletion is possible because the original third row has
length $D-2\ge s$.

Let $p_0$ be the number of first-phase deletions for the full
triangle. The extra deletions remove $J=3b+v_0\le s+9$ cells in
the first case and $J=3u+hs\le2s$ in the second. The remaining
area is at least $D(D+1)/2-p_0(2s+1)-J$. By the strip estimate
this is at least $2D-2$ whenever
$(2h_0-3)D-h_0^2-(2s+1)+4\ge2J$, with $h_0=s/2+1/5$.
For the first test at $s=3$ use $3b+v_0\le12$ and, if needed,
the exact recurrence for $D<80$. For $s\ge4$ substitute
$D\ge\max(41,s+2)$ in that inequality. In the second test substitute
$D\ge\max(101,s+2)$. The height is at most $D$ so the balancing argument applies.

\subsubsection*{Independence on prescribed lines}

For the $J$ list alone let $b_*=|\mathcal L|$. If $2b_*\le e+1$,
the rank equals the charge $w$. Indeed, distinct supports on the
line of $K$ and pairwise nonproportional directions modulo $K$
give pairwise skew projective lines. We may therefore prove the
stronger assertion of independence for the full $J_e$ spaces on
these lines. Dually, one must prescribe a form and its first
normal derivatives on each line. For one chosen line, products of two
linear forms vanishing on each other line have degree $2(b_*-1)$
and their restrictions span the whole binary power of that degree,
since the two lines in each pair are skew. Multiplying by arbitrary
forms of the remaining degree first supplies all values. Multiplying
instead by a linear equation of the chosen line and arbitrary forms
of degree $e-2(b_*-1)-1$ supplies the normal corrections independently.
This proves the assertion. For a lower bound with more blocks use a
common transverse direction. At its exponent $i$ the rank is
$\min(e-i+1,2b_i+v_i)+\min(e-i,b_i)$, where $b_i$ counts $l>i$
and $v_i$ counts $l=i$. This follows by the same binary calculation.
The common direction may be a limit of directions outside the original
hyperplane. In both tests a single direction prescribed in that
hyperplane is allowed.

\subsection{A uniform bound for the rank}

For a fixed prescribed list in degree $e$ we seek a single
allowance $G_e$ valid for every number $a$ of unrestricted blocks.
With $C=aq+w$ the bound takes the form
\begin{equation}\label{eq:allow}
 3\operatorname{rank}\ \ge\ \min\{3C,3N_e,2C+N_e-G_e\}.
\end{equation}
The first two terms give the ranks sought for independence and
spanning. The third interpolates between them. At $C=N_e$ the
allowance $G_e$ costs at most $G_e/3$ dimensions, and the bound
gives independence for $C\le N_e-G_e$ and spanning for
$C\ge N_e+G_e/2$. Between these thresholds the lower bound has
slope two thirds in the charge. We shall see how this choice
allows both images to improve the estimate, one through the free
cofactors and the other through the room left for them.

\subsubsection*{An initial estimate by concavity}

Assume $2|\mathcal L|\le e+1$, so the prescribed list alone is
independent. Even without this list, a sufficient
number of unrestricted blocks for spanning is
\[
 F_e=\sum_{i=0}^e \lceil M_i/p\rceil.
\]
Indeed, placing the last $\lceil M_e/p\rceil$ on the next
hyperplane fills the kernel by the truncated ternary theorem.
After one differentiation the remaining blocks fill by induction,
starting with constants.

The partitions on a trace may vary from block to block. The
following observation applies in any number of variables.

\begin{lemma*}[Interpolation for prescribed types]
For fixed preceding derivatives and a fixed prescribed list,
let $\rho(a)$ be the minimum generic rank over all lists of $a$
ordinary blocks of given degree and length. Its increments are
nonincreasing and lie in $[0,q]$, where $q$ is the ordinary charge.
If the rank attains the charge at $l$ and fills at $h\ge l$, it
attains the charge up to $l$, lies on or above the chord between
these endpoints and fills from $h$ onwards.
\end{lemma*}
\begin{proof}
The minimum is over finitely many lists of types, with parameters
general for each. Deletion and extension bound the increments by
$0$ and $q$. For a minimizing list at $a\ge1$ we repeat the last
type with independent parameters. Deleting either copy gives rank $\rho(a)$
on a common dense open set. The two sums contain the same prefix
and together span the enlarged list, so submodularity gives
$\rho(a-1)+\rho(a+1)\le2\rho(a)$. This proves the chord bound,
also for a single type.
\end{proof}

Interpolation between $(0,w)$ and $(F_e,N_e)$ proves \eqref{eq:allow} for
\[
 G_e=\max\{N_e-w,\ 2(w+qF_e-N_e)\}.
\]
Indeed the affine bound $(2C+N_e-G_e)/3$ lies below the chord
at both endpoints, and for $a\ge F_e$ the rank is already $N_e$.
Any smaller proved filling count may replace $F_e$. In particular,
for a list with prescribed blocks we can use the filling count
$\lceil(2N_e+G_e^{\mathrm{pure}})/(2q)\rceil$ from the unrestricted
case of \eqref{eq:allow}. We establish that case first, using only
the displayed $F_e$ as the initial filling count.

\subsubsection*{Improving the estimate by a cut}

The bound in \eqref{eq:allow} has the form
$\Phi_g(C,N)=\min\{C,N,(2C+N-g)/3\}$. The two images in
\eqref{eq:recur} improve it in complementary ways.

\begin{lemma*}[Combining the two images]
For $x,y\ge0$ we have
\[
 \min\{\Phi_{g_1}(C,N+x),\Phi_{g_2}(C+y,N)\}
 =\Phi_{\max\{g_1-x,g_2-2y\}}(C,N).
\]
\end{lemma*}
\begin{proof}
The smaller charge is $C$ and the smaller ambient dimension is $N$.
In the affine terms the gains are $x/3$ and $2y/3$.
\end{proof}

Let $z$ and $\beta$ be the charges of the prescribed blocks on
the next two traces. Their charges in the children are $w_1=w-z$
and $w_2=w-z-\beta$. Assume that the prescribed lists alone are
independent in the current state and both children, that the
children satisfy \eqref{eq:allow} with allowances $G_{e-1},G_{e-2}$,
and that the ternary test gives trace rank $\min(M_e,fp+z)$ for
the choices of $f$ below. The two relevant capacities are
\[
 t=\lfloor(M_e-z)/p\rfloor,\qquad U=M_{e-1}-\beta .
\]
If $t\ge0$ and $U\ge s\lceil(M_e-z)/p\rceil$, the following
allowance also gives \eqref{eq:allow} in degree $e$.
\begin{equation}\label{eq:improve}
 \max\{3(p-1),\ G_{e-1}+2(p-1)-st,\
 G_{e-2}+2(p-1)+2(s(t+1)-U)\}.
\end{equation}
We may use the smaller of the two allowances whenever both apply.

Indeed, if $a\le t$, placing all $a$ blocks on the hyperplane
gives independence by \eqref{eq:recur},
since the prescribed lists are independent and $sa+\beta\le M_{e-1}$.
For $a>t$ we take $f=t$ for $C\le N_e$
and $f=\lceil(M_e-z)/p\rceil$ for $C>N_e$. The excess
$\delta=fp+z-M_e$ has $|\delta|\le p-1$. With
$\delta_\pm=\max(0,\pm\delta)$ the trace rank is $M_e-\delta_-$
and the child charges are $C_1=C-M_e-\delta-sf$, $C_2=C_1-\beta$.

Adding a rank to $\Phi_g$ translates both arguments by that amount.
Thus after adding the trace and the respective offsets $sf,M_{e-1}$
in \eqref{eq:recur}, the two pairs of arguments are
\[
 (C-\delta_+,N_e-\delta_-+sf),\qquad
 (C-\delta_++U-sf,N_e-\delta_-).
\]
Since $U\ge sf$, the lemma gives the bound
$\Phi_{g}(C-\delta_+,N_e-\delta_-)$ with
$g=\max\{G_{e-1}-sf,G_{e-2}-2(U-sf)\}$.
The last two terms of \eqref{eq:improve} cover
$g+2\delta_++\delta_-$ since $t\le f\le t+1$.
By the choice of $f$, rounding reduces only the larger of $C,N_e$
(or one of two equal terms). Even after this loss that term is at
least $(2C+N_e)/3-(p-1)$. This accounts for the first term of
\eqref{eq:improve} and proves \eqref{eq:allow}.

\subsection{The two critical ranks}

We now choose the same full trace at both critical orders.
For $d>s\ge3$ we first fit as many ordinary blocks as possible.
If the remainder accommodates a jet we use one, then account for
the balance by double points and at most two simple points. Thus
\[
 f=\lfloor M_d/p\rfloor,\quad j=M_d-pf,\quad h=[j\ge s],
 \qquad 3u+v=j-hs,\quad 0\le v<3.
\]
This uses $b=h+u+v\le s/3+3$ additional blocks and leaves
$a=r-f-b$ unrestricted. In the first image of \eqref{eq:cut} the
enlarged list has length $s$ repeated $h+v$ times and length
$s-1$ repeated $u$ times. In the second we need only length $s-2$
repeated $u+v$ times. For the corresponding allowances $G',G''$,
it suffices that $a\ge0$ at the floor, that the initial ternary
test succeeds and that
\begin{equation}\label{eq:targets}
 G'\le sf-v-sh,\qquad
 G''\le 2(M_{d-1}-sf-hp-3u-5v).
\end{equation}
Indeed, with $C=rq$, $x=sf-v-sh$ and $y=M_{d-1}-sf-hp-3u-5v$,
the two charges are $C-M_d-x$ and $C-M_d-M_{d-1}+y$. Adding
the full trace and the respective offsets $x,M_{d-1}$ in
\eqref{eq:cut} gives the two bounds in the lemma with $N=N_d$
and $g_1=G'$, $g_2=G''$. Since the allowances are nonnegative,
\eqref{eq:targets} gives $x,y\ge0$ and $\max\{G'-x,G''-2y\}\le0$.
Thus the bound is $\min(C,N_d)$ at both orders, including the
case when they coincide.

\subsection{Summing the bounds over the degree}

The constant term in \eqref{eq:improve} is $3(p-1)=6s$.
For both lists in \eqref{eq:targets} we seek a bound of $6s$
at the required degree. We start with a common upper bound $I$
at degrees $E,E+1$. The numbers $c_i$ below measure how much
the recursive terms can save at successive degrees.
\[
 E=\max(40,2b-1,\lfloor d/3\rfloor),\quad
 I=N_{E+1}+2b(3E+4)+2(E+2)q,\qquad
 c_i=sM_i/p-6s-2d-20 .
\]
For $d\ge100$, assume $E+1<d-2$, $c_{E+1}\ge0$ and
\begin{equation}\label{eq:sum}
 I\le (s/p)(N_{d-2}-N_{E+1})-(6s+2d+20)(d-3-E).
\end{equation}
Then the allowances $G',G''$ in \eqref{eq:targets} can both be
taken at most $6s$.

Indeed, at most $b$ prescribed blocks survive at any degree.
Since $E\ge2b-1$, the prescribed lines alone are independent
throughout the range. At $E,E+1$ the initial estimate with
$q/p<3/2$ and $w\le b(3e+1)$ gives at most $I$. For $e\ge E+2$
the trace test at infinity applies since $e\ge40$ and $3b\le s+9$.
In particular $z,\beta\le s+9$, so
\[
 st\ge sM_e/p-(s+9)/2-s,\qquad s(t+1)\le M_e/2+s .
\]
The nonnegativity of $c_e$ ensures $M_e\ge 12s+4d+40$, hence
$U\ge s(t+1)$. The two recursive terms of \eqref{eq:improve} thus
decrease by at least $c_e$ and $c_e+c_{e-1}$ respectively, the
latter by $2M_{e-1}-M_e=M_e-2(e+1)$. The inductive bound is
$G_e\le\max(6s,I-\sum_{i=E+2}^e c_i)$. The right side of
\eqref{eq:sum} is precisely $\sum_{i=E+2}^{d-2}c_i$, so the
bound is $6s$ at both required degrees.

For $d>5000$ one may uniformly use $E=\lceil0.67d\rceil$ in the
preceding argument if $s>d/2$, and $E=\lceil0.4d\rceil$ otherwise.
These choices are at least $2b-1$ and $40$. To spell out the bounds,
$E+4\le0.671d$ or $0.401d$, respectively, and
$2b(3E+4)+2(E+2)q\le 9d^2$. Thus $I/d^3$ is bounded above by
$0.671^3/6+9/5000$ or $0.401^3/6+9/5000$.
For \eqref{eq:sum} the corresponding lower bounds for the right side divided
by $d^3$ are
\[
 0.499(1-0.671^3)/6-9/5000,\qquad
 (3/7)(1-0.401^3)/6-9/5000 .
\]
Here $N_{d-2}\ge d^3/6- d/6$, with the linear error absorbed by
the slack in $9d^2$. Both comparisons are strict. Also
$c_{E+1}\ge (3/7)(0.4d)^2/2-8d-20>0$.
Finally $sf\ge3M_d/7-s$, $sf\le M_d/2$ and $b\le s/3+3$ give
\eqref{eq:targets} and $f+b\le\lfloor N_d/q\rfloor$ directly.

\subsection{The bounded degrees}
For $401\le d\le5000$, \code{bandcheck} tests \eqref{eq:sum} on intervals of $s$,
using the lower endpoint for $s/p$ and the upper for $p,q,b$
when an upper bound is needed. It uses the resulting common $E$
and checks \eqref{eq:targets} with $6s$ in place of each allowance, and the budget
for $a$. On short intervals it can test \eqref{eq:sum} separately or compute
\eqref{eq:improve} at every step. For $4\le d\le400$, the program uses \eqref{eq:sum} only
from degree 100 and can revert to \eqref{eq:improve} or a direct recursion.

For the direct recursion one can work backwards from the desired
lower bound $X$. By \eqref{eq:recur} the two child ranks needed are
$X-t_0-sf$ and $X-t_0-M_{e-1}$. At the root any admissible
$f,u,v,h$ with $a=r-f-u-v-h\ge0$ may be used, with $v+sh$ added to
the first request to account for enlargement. An established lower
bound, \eqref{eq:allow} or the prescribed blocks alone may suffice.

There is also a useful case in which a single ordinary block fills,
namely $s\ge N(4,e-1)$. In degree zero this is the assertion about
constants. In positive degree choose an affine chart with base $L$
outside every preceding kernel. The reciprocal evaluation calculation
gives full cofactor rank on the monomials through order $e-1$.
Multiplication by all variables gives full rank through order $e$.
To isolate these monomials we scale the complementary variables
toward zero, retaining the pivot columns through this order. The
limit contains $L^{d-e}S^eV$. Differentiation by the preceding
covectors maps this space onto $S^eV$, triangularly in complementary
degree with nonzero diagonal since none kills $L$.

In \code{four\_target} every ordinary cut decreases $e$, and
interpolation at the same $e$ uses only a previously proved table.
Only successful derivations give lower bounds. The ordinary tangent
matrices of \sect{sec:matrix} settle the nine remaining formats,
completing the proof of Theorem~\ref{thm:four}.

\section{Propagation in the number of variables}\label{sec:propagation}

We now ask when the passage from four to five variables can be
repeated in all higher dimensions. The useful quantity is the
codimension left before inserting the last few blocks into the first
image. We shall obtain a sufficient condition that persists as the
dimension increases. Both this condition and the bounds on the
remaining finite set of triples $(n,d,s)$, which we call formats,
are independent of the individual exponents.

\subsection{Inserting general subspaces}

Our argument adapts the stationarity method of Blomenhofer and
Casarotti~\cite[Lemma~3.2 and Theorem~4.7]{BC}. Their lemma treats
a stationary intersection in an irreducible module and their theorem
applies it to Chow varieties. For several families see also their
bounds for joins and diagonal stationarity
\cite[Theorem~3.3 and Lemma~3.6]{BCJ}. For the full linear group,
Lemma~2.3 of the archived text of~\cite{PW} gives the insertion
estimate and the triangular bound for one family. The revised lemma
also takes account of the intersection dimension.

After differentiation our supports may have to lie in a prescribed
hyperplane. We therefore need the same argument for the stabilizer
of $H$, whose action on $R_e$ is reducible. The additional hypothesis
$DU=R_{e-1}$ will rule out a proper stationary sum in this case.
We give the proof for both groups.

\begin{lemma}[Insertion]\label{lem:insert}
Let $e\ge1$. Let $U\subset R_e$ be the sum of independently general members of
irreducibly parametrized families of subspaces. Let $W$ be a fresh
general member of dimension $k$ of such a family. Assume that every
family is invariant under the same group and that $M_0$ bounds all
individual dimensions. The group is either $\mathrm{GL}(V)$ or the
stabilizer of $H=\ker D$ in $\mathrm{GL}(V)$. In the latter case assume
$DU=R_{e-1}$.

Then
\begin{equation}\label{eq:insert}
 \operatorname{codim}U>(k-1)M_0\quad\Longrightarrow\quad U\cap W=0 .
\end{equation}
\end{lemma}
\begin{proof}
Suppose that $U$ is proper and the generic intersection is nonzero.
We claim that adjoining to $U$ a further general member of some
family already present must strictly increase $\dim(U\cap W)$.
Otherwise all sums of maximal dimension would contain a common
nonzero invariant subspace.

Indeed, under the contrary assumption we can pass from one general
list to another by exchanging members one at a time. At each exchange
the two intersections with a fixed general $W$ lie in the intersection
for the enlarged list, which has the same dimension. Thus the two
lists have the same intersection in $W$. This holds on a dense open
set of pairs, since only finitely many intermediate lists are required.
Fixing $W$ and the first list generally leaves a dense open set of
second lists whose sums contain the same nonzero subspace of $W$.
On the invariant open set of maximal sum rank, membership of a fixed
vector in the sum is closed by minors. Hence the intersection of
\emph{all} sums on that set is a nonzero invariant subspace.

In the first case no nonzero proper invariant subspace exists.
Diagonal substitutions extract monomials by interpolation and shears
transfer exponents. In the second case the same substitutions within
$H$, together with $x\mapsto x+L$ for $Dx=1$ and $L\in H$, show that
every nonzero invariant subspace contains $S^eH$. Indeed, from a
monomial $x^i M$ with $M\in S^{e-i}H$ the coefficient of $t^i$
under $x\mapsto x+tL$ gives $L^iM$, and $\mathrm{GL}(H)$ spans
$S^eH$ from it. Thus $U$ would contain $\ker D$ in degree $e$.
Since $DU=R_{e-1}$, this forces $U=R_e$.

Consequently the intersection grows strictly as long as the sum
is proper. Surjectivity persists under enlargement. Starting from
a positive intersection in $W$, at most $k-1$ enlargements suffice
to fill, since at dimension $k$ no further increase is possible.
The total dimension added is at most
$(k-1)M_0$, proving \eqref{eq:insert}.
\end{proof}

\begin{corollary}\label{cor:room}
For independently general members of one irreducibly parametrized
$\mathrm{GL}(V)$-invariant family of $k$-planes in $R_e$, the
codimension before the first increment smaller than $k$ is at most
$k(k-1)/2$. Also $a$ such members fill whenever
$ak\ge N(n,e)+k(k-1)/2$.
\end{corollary}
\begin{proof}
Before the sum fills, successive positive increments smaller than $k$
strictly decrease by the exchange argument. Their sum is at most
$1+\cdots+(k-1)$. This bounds the remaining codimension just before
the first smaller increment. If $a$ members have not filled, their
total loss from full increments is also at most $1+\cdots+(k-1)$.
\end{proof}

\subsection{Projected tangents and the insertion bounds}

The two images play different roles in the propagation argument.
We want independence in the first and spanning in the second.
Let $q=q_n(s)$, $d>s\ge3$ and $n\ge4$. The first images of $a$
general ordinary blocks are independent if
\[
 N(n,d-1)-(a-1)q>q(q-1)/2.
\]
Indeed, in the collinear limit with $DL\ne0$ the first image is
a general $J_s$ in degree $d-1$. These spaces form a single family
invariant under the full linear group, so Corollary~\ref{cor:room}
gives the assertion by specialization.

In degree $e=d-2$ the second images span for $d=4$ and $a\ge n$.
We may specialize the original blocks to spaces containing $L^3V$.
For $DL\ne0$ their second images contain $LV$, and $n$ general
choices of $L$ span $V$. For $d\ge5$ a sufficient condition is
\begin{equation}\label{eq:second}
 aq\ge N(n,e)+q(q-1)/2 .
\end{equation}
When $s\le e$ the same collinear limit suffices. When $s=e+1$
the degree is too small for that limit to retain all $q$ dimensions.
We use a plane in place of a line. In three variables, choose the
affine chart based at $L$ and take all factors there. The resulting
block is the direct sum of the ternary block and $n-3$ copies of its
cofactor space times the remaining variables. We scale the two
affine variables with weights slightly perturbing total degree.
The first $2s+1$ positions of the triangle are pivots by the gradient
test, since $N(3,e)\ge2s+1$ for $e\ge3$, and these positions lie in
the square. The first $s$ positions are cofactor pivots by reciprocal
evaluation and have degree at most $e-1$, since $N(3,e-1)\ge s$.
The limit has precisely these monomials in the respective summands.
Their complementary exponents form a lower set of total degree at
most $e$, including the extra variable in each cofactor summand.
For any frame with $DL\ne0$ the second derivative maps the limit onto
the very same set in degree $e$. Its matrix is triangular in complementary
degree with nonzero diagonal. The resulting spaces sweep a dense
part of a single $\mathrm{GL}(V)$-orbit of $q$-planes. The spanning
assertion of Corollary~\ref{cor:room} for this family gives
\eqref{eq:second}.

\subsection{Propagation with auxiliary double points}

Ordinary blocks alone need not fit a trace exactly. It is useful
to prove independence with some auxiliary double points still
present, since a transverse block in the next dimension can supply
a double point on the trace. In this way we can reduce the number
of auxiliary points until only ordinary blocks remain.

For an ambient double point $B=L^{d-1}V$ supported in the
hyperplane, the trace is obtained by restricting the multipliers
to that hyperplane. Suppose that in $m=n-1$ variables the sum
of $f$ ordinary blocks and $b$ general double points of this
trace type is direct. Each of these double points has one dimension
less than $B$. Let
\[
 p=q_m(s),\quad M=N(m,d),\quad v=M-pf-mb,\quad R=N(n,d-1).
\]
Here the third quantity counts the trace dimensions still to be
filled. In dimension $n$ we seek $r$ ordinary blocks and $j$
double points with $0\le j\le b$. Of the $r$ blocks we put $f$
in $H$ and use $u=b-j$ transverse blocks to supply the missing
double points. A further $v$ moving transverse blocks account for
the unfilled dimensions, leaving $a=r-f-u-v$ unrestricted blocks.

All $j$ double points have supports in $H$. Each contributes a
double point to the trace and one free power to the first image.
Thus the trace fills by the hypothesis and the $v$ simple powers.
The free powers and cofactors have total charge $F=sf+j$. The
total excess and the enlarged first-image charge before these
insertions are respectively
\[
 E=rq+jn-N(n,d),\qquad C_1=aq+qv+(q-m)u=R+E-F+v .
\]
We require the preceding spanning test for the $a$ unrestricted
second images and the one-family independence test for the $a$
first images in the collinear limit. Both conclusions hold
simultaneously for general unrestricted blocks. Their first images
therefore map onto $R_{d-2}$ under $D$, precisely the stabilizer
hypothesis of Lemma~\ref{lem:insert}.

We can now insert the $v$ enlarged $J_s$ spaces followed by the
$u$ blocks $J_{s-1}$, both supported on $H$. All the families
are invariant under the stabilizer of $H$, and surjectivity
persists. In each nonempty batch the codimension is smallest
before the last insertion. The two strict codimension tests are
\[
 R-(a+v-1)q>(q-1)q,\qquad R-C_1+q-m>(q-m-1)q ,
\]
respectively. After discounting $v$ and
inserting the $F$ free columns, \eqref{eq:cut} gives rank at least
$M+\min(R,R+E)$.

With auxiliary points still present we need only independence at
the floor of $(N(n,d)-jn)/q$ for $j>0$. At $j=0$ we test both
critical orders. The procedure \code{extend} checks the inequalities
at these orders. Section~\ref{sec:refine} gives two alternatives
when some supports can be moved into $H$ together. A search
over a restricted set of values of $j$ can prove maximal rank
but cannot establish a defect.

For the initial step we may use double points alone, with
$b=\lfloor M/m\rfloor$, $f=0$ in $m=5$ variables for $d\ge5$, or
$m=6$ for $d=4$. Alexander--Hirschowitz gives independence, also
if we start again at any larger $m$. Each successful step supplies
$j$ as the next $b$ and the proved floor as $f$. A new start makes
no assertion about dimensions skipped. Once we reach $j=0$ and
the next step satisfies the uniform estimate below, we have an
infinite interval of ordinary ranks. Its starting dimension is
recorded by \code{first\_tail}.

\subsection{An interval extending to all larger dimensions}

When $b=j=0$ the only input we need is independence at
$f=\lfloor M/p\rfloor$ in the preceding dimension. With $P=M/m$,
the following conditions suffice for the step at both critical orders.
\begin{equation}\label{eq:tail}
 m\ge4,\qquad P\ge q^2+4q,\qquad md\ge3(m+d-1).
\end{equation}
Indeed $P-s\le sf\le4P/3$, $0\le v<p$, $|E|<q$, and
$N(m,d-1)\ge3P$. Thus
\[
 aq=R+E-sf-(q-1)v\ge N(n,d-2)+5P/3-q-q^2 .
\]
This implies \eqref{eq:second}, or $a\ge n$ for $d=4$ since $q\ge n$.
The room before the last member of the first two batches together
is $sf-E-v+q>q(q-1)$, using $p=q-s$. This proves both insertion
tests. Once true, \eqref{eq:tail} persists with increasing $m$, since $P$ grows
by $(m+d)/(m+1)\ge((m+1)/m)^2$ and $q$ grows by at most $(m+1)/m$.
At $m=4$ we have $q\le4d-3$, since $s<d$. Hence
\[
 24(P-q^2-4q)\ge d^2(d-378)+203d+78 .
\]
The right side is nonnegative for $d\ge378$, when the last inequality
in \eqref{eq:tail} also holds. This cutoff is sharp for the uniform
test at $m=4$, since the right side equals $-65520$ at $d=377$
and equality in the estimate holds for $s=d-1$. For each smaller
degree the finite calculation finds a starting dimension for every
length under consideration.

\section{Projected rank bounds in higher dimension}\label{sec:counts}

Near a critical order the remaining codimension may be too small
for the insertion estimates of \sect{sec:propagation}. We can still
use the two projections if we remember the lines on which the
prescribed blocks are supported. Our aim is to bound the numbers
of unrestricted blocks that ensure independence or spanning in
each image. Throughout, an unrestricted projected block in degree
$e$ has charge $q=q_n(s)$ even when its image has smaller dimension.

\subsection{Prescribed lines}

The pencil construction for \eqref{eq:recur} works in all dimensions $n\ge4$
with $K$ of dimension $n-2$. In the trace the old covectors are all
proportional and the prescribed points lie on their common kernel.
A pure projected state has unrestricted blocks only. In dimension
three it has the exact truncated rank proved above. In dimension four
with $e>s$ we may use the four-variable proof in degree $e$ whenever
it uses no direct ordinary matrix in that degree. Indeed it works
with any preceding product of covectors in the pencil. The initial
ternary test has a repeated derivative. Normalize the affine chart so
this direction differentiates $X_0$. The repeated derivative rescales
rows and commutes with $X_0\mapsto X_0+cX_i$, the complementary
scalings, and the exchanges of $X_1,X_2$. Hence the initial double
point deletion and subsequent horizontal jet deletion still work.
To use the motions at the new first cut one first realizes $J_s$
in degree $e$ by the collinear limit and differentiation for supports
avoiding the old kernels. On the new hyperplane this is a dense
condition. After the motions one can specialize supports into $K$
in the two image tests by openness, using the resulting $J$ spaces
directly. This explains the exclusions in \code{proj4}.

To begin the induction we need independence for the prescribed
lines alone. Let $B(n,e)$ be a certified number of independent
general full $J_e$ spaces in degree $e$, with a point of each line
in $K$. For $e\ge1$ the skew line argument gives at least
$\lfloor(e+1)/2\rfloor$. This is the bound we use in four variables,
and $B(n,0)=0$.

For $n\ge5$ and $e\ge2$ fix a hyperplane $H'$ transverse to $K$.
Each line outside $H'$ contributes a double point in each of two
successive kernels, in degrees $e$ and $e-1$. Let
\[
 t=\lfloor e/2\rfloor,\qquad c=B(n-1,e-1),\qquad
 b=\min\{B(n,e-2),tc\},\qquad k=c-\lceil b/t\rceil .
\]
Each reserved line accommodates up to $t$ independent double points
in both kernels. For $b$ outside lines we reserve $\lceil b/t\rceil$
of the $c$ available lines in the hyperplane, possibly all of them.
The other $k$ lines contribute their full spaces. Thus $b+k$ is a
valid independence count in \code{line\_budget}.

To prove this, we place $k$ lines inside $H'$ meeting $K\cap H'$.
The other $b$ lines meet $H'$ at
independently general points and pass through general points
of $K$ outside $H'$. They are general among the required lines.
Two differentiations by the covector of $H'$ remove the inside
lines from the image. To account for their contribution we examine
both kernels. In degree $e$ the first contains

\begin{itemize}
\item $k$ full line spaces inside $H'$,
\item $b$ double points of $H'$ at the intersections with the other lines.
\end{itemize}

In the first image the inside lines give their ordinary binary powers
of degree $e-1$ and the outside lines give full line spaces in degree
$e-1$. In the kernel of the second cut we therefore have the $k$
binary powers and $b$ double points of $H'$ in degree $e-1$. In the
second image we have $b$ full line spaces in degree $e-2$.

To see that both kernel lists are independent, in either calculation
we may specialize the $b$ points in groups of at most $t$ to
$\lceil b/t\rceil$ additional general lines meeting $K\cap H'$.
In either degree $i=e-1,e$ the
double points within one line are independent by binary interpolation
since $2t\le i+1$. They lie in its full line space. The $c$ full
line spaces are independent by induction in degree $e-1$, and also
in degree $e$. For the latter monotonicity, a relation among the
degree-$e$ spaces can be differentiated by any covector, giving a
relation in degree $e-1$ on the same lines. Each individual term
therefore has all derivatives zero. The second image is independent
by induction in degree $e-2$. For an inside line the two kernel
charges sum to $((n-2)e+1)+e$, and for an outside line the charges
sum to $2(n-1)+((n-1)(e-2)+1)$. Each is $q_n(e)$. This counts the
two kernels that would be lost by looking only at the second image.

Shorter $J_l$ lie in the full line spaces. The one horizontal
direction in the first test of \eqref{eq:cut} is permitted here. Indeed a common
change of frame preserving $K$ can send the direction modulo $K$ of
one of the general lines into $H/K$. Equivalently the free choice of
the pencil's original member can be made after the line test. The
line test uses no ordinary projected blocks. In the recursive
bounds the same direction can be retained, since each new member
of the pencil can be chosen transverse to it.

\subsection{Independence and filling counts}

For a prescribed list of charge $w$, let $l,h$ be the numbers of
additional ordinary blocks certified for independence and filling,
respectively. By the interpolation lemma of \sect{sec:four} the
rank bound $L(a)$ follows $w+qa$ up to $l$, the chord from
$(l,w+ql)$ to $(h,N(n,e))$ rounded up, and then $N(n,e)$.
When $l=h$ the endpoints agree.

There are two ways to use this bound. For a given number of blocks
we round the ordinate up, since the rank is integral. For a given
rank we can instead invert the \emph{unrounded} piecewise linear
bound and round the number of blocks up. This is the convention
of \code{mincount}. It can require more blocks than would suffice
if we rounded the rank first.

\subsubsection*{Starting counts in four variables}

For pure states in four variables with $e\le s$ we can apply
\eqref{eq:recur} directly for successive values of $a$ until the
image spans. Starting with the one-block bound, we consider values
of $f$ near $\min(a,\lfloor N(3,e)/(2s+1)\rfloor)$ and retain
also the lower bound for $a-1$. This reaches a filling count, since
we may place $\lceil N(3,e)/(2s+1)\rceil$ blocks on the hyperplane
and leave a filling list in the first image. The two counts $l,h$
so obtained give the allowance $\max(N(4,e)-lq,2(hq-N(4,e)))$
in \eqref{eq:allow} by the chord argument. Conversely, we can
deduce counts from \eqref{eq:allow} with the pure allowance of
\eqref{eq:improve}. Direct line matrices give another source of
counts, as explained below.

\subsubsection*{Passing from the two images to the original list}

We first establish the pure counts and the line bound at $(n,e)$.
For a prescribed list within the line bound we can start with
$l=0$ and take $h$ equal to the pure filling count at the same
$(n,e,s)$. To improve these endpoints we use a trace in $m=n-1$
variables and two images in degrees $e-1,e-2$.

Let $p=q_m(s)$ and $U=N(m,e-1)$. The prescribed list has charge
$w$ and successive trace charges $z,\beta$. All counts refer to
ordinary blocks in addition to this list. We place $f$ on the
trace and leave $k$ unrestricted. Let $t_l,t_h$ be the trace
counts and $L_1,L_2$ the two child bounds.

\begin{itemize}
\item For independence take $f\le t_l$ with $j=U-\beta-sf\ge0$,
  and $k$ at most the first child's independence count. The trace
  and first child then attain their charges. The unused room one
  degree lower allows a deficit of at most $j$ in the second child.
  Thus $L_2(k)\ge w-z-\beta+qk-j$ gives
  independence at $f+k$ by \eqref{eq:recur}.
\item For spanning take $f=t_h$ and $k$ at least the second child's
  filling count. The free cofactors can supply up to $sf$ missing
  dimensions in the first image. Thus $L_1(k)\ge N(n,e-1)-sf$
  gives spanning at $f+k$ by \eqref{eq:recur}.
\end{itemize}

Since the chord slopes lie between zero and $q$, the deficit
$w-z-\beta+qk-L_2(k)$ is nondecreasing in $k$. In a pure state
the sum of the trace and first-image filling counts also suffices
for spanning.

For the lists arising from the two motions the possible lengths
are $e-o$ and $e-o-1$ for a fixed offset $o$. A positive length
contributes $m$ in the trace, a zero length contributes one and
a negative length contributes zero. Applying the same rule after
decrement gives $\beta$. At any degree we use the line bound only
if the number of prescribed blocks of nonnegative length is at
most the certified number of lines for that degree.

In the program \code{caps} records the endpoints and \code{lowrank}
evaluates $L$. For spanning, \code{capstep} uses the sufficient
count obtained by \code{mincount} from the unrounded bound for
$L_1$. The four-variable calculation is \code{pure\_four\_slots},
and \code{jetcaps} applies the recurrence to the two lengths,
omitting lists that exceed the line bound.

\subsection{The trace with points at infinity}

It remains to justify the independence count used on the trace.
For this subsection only, $n$ counts the variables \emph{on the
trace}. There are two configurations. In the first, $b$ double and
$v_0$ simple points lie on the hyperplane at infinity and the old
covectors are proportional to its equation. The prescribed spaces
are independent as trace subspaces of a list covered by the line
bound. In the second, only simple points occur. They lie on the
common codimension-two subspace of a pencil containing the old
covectors. Ordinary interpolation gives independence for up to
$N(n-2,e)$ such points. This size condition is checked on descent,
or by the binary capacity inequality at the last ternary cut.

A derivative killing the supports annihilates a simple point and
takes a double point to a simple one. Hence two differentiations
annihilate the entire prescribed list, and pure independence in
degree $e-2$ gives a first lower count. When all points are simple,
one differentiation suffices.

We can often do better by specializing the points to a codimension-two
subspace inside the hyperplane at infinity and cutting by a fresh
hyperplane through that subspace. In the all-simple pencil case
we use the subspace already fixed. The new trace has the same
numbers of double and simple points in one fewer variable.
Above four variables we descend only when the number of points
fits the line bound in the smaller dimension. Indeed, in a space
of dimension $m$ the double points supported on a hyperplane can
be specialized to $J_1$ spaces on a codimension-two subspace.

The first image now has just $b$ simple points on the common
subspace, and the second has none. Thus the independence argument
applies with $w=nb+v_0$, $z=(n-1)b+v_0$, $\beta=b$. In four
variables the second-image estimate used by \code{edge4}
follows from \eqref{eq:allow}. It suffices that $k$ satisfy
\[
 qk\le\min(N(4,e-2)+j,\ N(4,e-2)+3j-G_{e-2})
\]
or that it lie within a previously proved independence count.
This is the trace calculation in \code{edgecap} and its four-variable
case \code{edge4}, where \code{planar\_aux} handles the ternary trace.

\subsection{Using the counts at the original degree}

We return to the original number of variables. Repeated passage to
the trace forces us to allow, besides the $r$ ordinary blocks,
$b_0$ general double points and $j_0$ general binary jets of length
$s$, each spanned by $L^{d-i}A^i$ for $0\le i<s$. Placing these
extra objects on the hyperplane gives $mb_0+sj_0$ dimensions of
trace charge and $b_0$ free powers in the first image. With the
choices $f,u,v,h,a$ of
\eqref{eq:cut}, the trace uses the next lower dimension with $f$ ordinary,
$b_0+u$ double points and $j_0+h$ jets, followed by the $v$ simple
powers. On a final ternary trace each jet removes the first $s$
cells on the axis, after which each double point removes lengths
$(2,1)$. We compress after every deletion. The positions and
directions vary independently for these successive tests.
The procedure \code{plane\_free} checks that the deletions fit
and the ordinary diagram argument succeeds on the remainder.

With trace rank $t_0=\min(N(m,d),fp+m(b_0+u)+s(j_0+h)+v)$ and
target $X=\min(N(n,d),rq+nb_0+sj_0)$, the required lower bounds
in \eqref{eq:cut} for the same lists as in \eqref{eq:targets} are
\[
 X-t_0-sf-b_0+v+sh,\qquad X-t_0-N(m,d-1).
\]
For the second bound we may even omit the prescribed blocks.
The trace calculation decreases dimension, while the two image
bounds use the projected counts independently. A successful
unprojected matrix calculation alone gives no projected rank
assertion. These are the tests in \code{caproot}, with
\code{four\_target} in dimension four. At an ordinary root
\code{capboth} succeeds only if every distinct critical order passes.

\section{The mixed quartic}\label{sec:quartic}

For the remaining mixed quartic after Proposition~\ref{prop:two}
we can use a simple factor to restrict directly. The advantage is
that we already know the ranks of the tangential cubics that occur
in the residual.

\begin{theorem}\label{thm:quartic}
For $\lambda=(2,1,1)$ all orders in all dimensions have the expected rank.
\end{theorem}

For $A^2BC$ we can cut through $B$ without touching the square.
Reduction modulo $x$ gives the trace, and division of the part in
$(x)$ by $x$ gives the residual. Their ranks add to the total rank.
When $B=x$ the residual is a tangential cubic. The difficulty at
a critical order is to fit the trace to its dimension. Two products
that share both simple factors have a common tangent column on the
trace. By varying the lifts of one factor we recover the difference
of the two columns in the residual. Larger groups give one such
adjustment for each pair.

\subsection{Spaces with common factors}

For a group of tangents sharing both simple factors the loss on
the trace equals the number of pairs, $D_k=k(k-1)/2$. The table lists the spaces needed to follow such
groups through subsequent cuts. In the notation $a,b,z,g,h$ the
first three entries count ordinary spaces, multipliers and paired
multipliers, and the last two record the sizes of the two kinds
of groups. We write $\varnothing$ for an empty list and count
entries with multiplicity in sums.

\begin{center}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Space & Generators & Charge in $n$ variables\\
\midrule
Ordinary & $T(A^2BC)=ABC V+A^2B V+A^2C V$ & $3n-2$\\
Multiplier & $A^2C V$ & $n$\\
Paired multiplier & $A^2\langle L,M\rangle V$ & $2n-1$\\
Group $G_k$ & $\sum_i T(A_i^2BC)$ & $k(3n-2)-D_k$\\
Group $H_k$ & $\sum_i A_i^2C V$ & $kn$\\
Special space & $A^2\langle A,C\rangle V$ & $2n-1$\\
\bottomrule
\end{tabular*}
\end{center}

The corresponding cubic spaces are the ordinary tangent, the power
and the group. Their generators are $T(A^2C)=AC V+A^2V$, $A^2V$
and $\sum_i T(A_i^2C)$, with charges $2n-1,n,k(2n-1)-D_k$,
respectively. In each group $k<n$.

There is a common reason for the loss of one dimension per pair
here and of four in \sect{sec:split}. It also identifies the
columns that recover the loss.

\begin{lemma*}[Tangents with a common product]
In degree $d\ge3$ the common product $U=BH$ has $d-2$ distinct
linear factors. The private quadratics $P_i$, $1\le i\le k$, are
either all squares $A_i^2$ ($\nu=1$, $k<n$) or all products
$A_i B_i$ ($\nu=2$, $2k\le n$). All letters are general.
With $E_i=C(P_i)$ and $s=d-2+\nu$ we have
\[
 \dim\sum_i T(UP_i)=kq_n(s)-\nu^2 D_k,\qquad
 \dim\sum_i P_i V=kn .
\]
Displacing $B$ separately in the $k$ products in the cutting
direction $x$ yields, in the limit, a residual subspace
\[
 W_k=\sum_i C(UP_i)+H\sum_{i<j}E_i E_j
 \ \subseteq\ \sum_i T(HP_i),\qquad
 \dim W_k=ks+\nu^2 D_k .
\]
\end{lemma*}
\begin{proof}
In coordinates given by the $\nu k$ private letters and a
complement, the $P_i$ have independent linear multiples by
disjoint monomial supports. The same holds modulo each $L\mid U$.
Indeed, the private letters remain independent there unless
$\nu=2$ and $n=2k$. In this case $(P_1,\ldots,P_k)$ is the
intersection of the prime ideals selecting one coordinate from
each pair, by monomial membership. None contains $L$. Thus
$\sum_i P_i M_i=LQ$ for linear $M_i$ forces $Q$ into the ideal,
hence into the span of the $P_i$. Each $M_i$ is therefore a
multiple of $L$.

The private variations span $U(\sum_i E_i)V$, of dimension
$\nu kn-\binom{\nu k}{2}$. Modulo each $L\mid U$ only the
variations at $L$ survive. Cancelling $U/L$ gives $k(n-1)$
dimensions, since the multipliers proportional to $L$ give
$UP_i$, already in the private span. Thus the loss is
$\binom{\nu k}{2}-k\binom{\nu}{2}=\nu^2D_k$, one for each product
of a private letter from $P_i$ and one from $P_j$, $i<j$.

For $U_i=(B+c_i\tau x)H$ with distinct $c_i$, each such product
$M$ gives two lifts of the same trace column, with
\[
 \frac{U_iM-U_jM}{(c_i-c_j)\tau x}=HM .
\]
Adjoining these differences in the residual to the omissions of
$U_iP_i$ before letting $\tau\to0$ gives $W_k$. A nonzero minor
in the limit persists for general $\tau$. Modulo $B$, cancellation
of $H$ leaves the $P_i$ and these products. They are distinct
monomials in the private letters. Even for $\nu=2$, $n=2k$ they
remain independent, since no nonzero multilinear form of degree
at least two is divisible by $B$, which involves every letter.
Indeed degrees in each letter add in a product. Reduction modulo
the other common letters separates the remaining $(U/L)P_i$, and
cancellation of $U$ separates the private omissions. The inclusion
follows by using $B$ or a private letter as multiplier in $T(HP_i)$.
\end{proof}

For $\nu=1$, $U=C$ and $U=BC$ give the cubic group and $G_k$,
respectively, while $C\sum_i A_i^2 V$ gives $H_k$. A plane times
$V$ has dimension $2n-1$ by monomial counting. These are the
charges in \code{cubcount} and \code{quartcost}.

\subsection{Cubic tests}

The cubic residuals below require only independence in $n\ge6$.
In the absence of groups, Alexander--Hirschowitz settles a list of
powers alone. A mixed list is independent by Proposition~\ref{prop:two}
if there is room to enlarge every power to an ordinary space.
Alternatively, \eqref{eq:insert} allows the powers to follow the ordinary
list if the codimension before the last power exceeds $(n-1)(2n-1)$.

For either kind of private quadratic, a cubic group with common
letter $x$ gives $k$ trace multipliers $\bar P_i(V/\langle x\rangle)$
and a quadratic residual containing $EV$, where $E=\sum_i E_i$.
Here $\dim(EV)=\nu kn-\binom{\nu k}{2}$. Modulo $EV$
we work in $S^2(V/E)$. Thus the other groups have independent
omissions there if $\sum_i(\nu i+1)\le n-\nu k$, summed over
their sizes with multiplicity. Indeed, disjoint coordinates for
the private and common letters give $(\nu+1)i$ distinct monomials
per group. For $\nu=1$ the multipliers are powers, $EV$ has dimension
$kn-D_k$ and the other groups give $A_j^2,A_j C$.

The other groups, ordinary spaces and multipliers retain their
types on the trace. Once the group columns are fixed, each ordinary
tangent supplies $\nu+1$ free cofactors and each multiplier one free
product by Lemma~\ref{lem:cofactor}. The trace is tested recursively
in dimension $n-1$ and the residual charge compared with $N(n,2)$.
The two charges sum to the original charge. Here and in the cuts
below, the trace and residual conditions are open on the same
irreducible parameter space, so they may be established separately.

\subsection{Cutting a quartic list}

Here $m=n-1$. The trace of a general ordinary space is again ordinary,
leaving three free cofactor columns in the residual. Specializing
$B=x$ reduces the trace to a multiplier and leaves an ordinary cubic.
For a general multiplier the trace is again a multiplier and the
residual contains the single product $A^2C$. These products span the
cubics since they specialize to all cubes. When $C=x$ the entire multiplier
passes to the residual as a power. A paired multiplier with $L=x$
gives a multiplier on the trace and a power in the residual.

The same distinction governs the groups. At $B=x$ a group $G_k$
gives $H_k$ on the trace and a cubic group in the residual. At $C=x$
a group $H_k$ contributes only $k$ residual powers. Finally the
special space at $A=x$ contributes only $T(x^2 C)$ in the residual.
There is at most one such anchored cubic, so a common change of frame
takes its square factor to $x$ while leaving the other families general.

Two multipliers can save one dimension on the trace. In any
degree, for $P=RA^\ell$ of degree $d-2$ with $\ell\ge1$, the pair
$PLV,R(A+tx)^\ell MV$ gives a paired trace of charge $2m-1$.
In the residual the two products and the divided difference
$(R(A+tx)^\ell ML-PLM)/(tx)$ give in the limit
\[
 PL,\qquad PM,\qquad \ell RA^{\ell-1}LM .
\]
Up to scalars these are the cofactors of $PLM$ labelled by $M,L,A$.
For independently general letters of the prescribed multiplicities
Lemma~\ref{lem:cofactor} makes them free in any fixed quotient.
Here $P=A^2$ gives $A^2L,A^2M,2ALM$. All rescaled differences
can be adjoined simultaneously before taking the limit.

Suppose $f$ of the $a$ ordinary spaces and $j$ of the $b$ multipliers
remain off the cut, with $l$ pairs among those $j$. With
$\epsilon=1$ for the special space and zero otherwise, the trace
list is
\[
 (m, f, a-f+j-2l+z, l, \varnothing,g).
\]
The cubic list is
\[
 (n,a-f+\epsilon,b-j+\textstyle\sum h+z,g)
\]
along with $3f+j+l$ free columns. For the two ranks to add to the
desired bound, we require the trace charge minus $N(m,4)$ to lie
between zero and the original charge minus $N(n,4)$, in either
order. Then it suffices to attain the minimum of charge and dimension
on each side. The program checks these identities exactly.

Two special cases allow us to conclude without another cut.
For multipliers alone, setting $C=A$ reduces the question to
Alexander--Hirschowitz for $n\ge6$. For a list consisting of ordinary
spaces and multipliers, each multiplier lies in a fresh ordinary
space obtained by adjoining an independently general simple factor.
The enlarged list belongs to a single invariant family. Thus
Corollary~\ref{cor:room} gives the triangular codimension bound
for independence of the enlarged list, and hence of the original
subspaces. The remaining direct matrix calculations are described
below.

\subsection{The first quartic cut}

At a critical order, setting $B=x$ in $r-f$ ordinary spaces
gives a coarse adjustment of the trace. Grouping some of the
other $f$ into $G_k$ reduces its charge by $D_k$ per group.
For $U=BC$ the lemma on tangents with a common product recovers
these dimensions in
\[
 W_k=\langle A_i BC,A_i^2 B,A_i^2 C, A_iA_j C\ (i<j)\rangle
 \subseteq \sum_i T(A_i^2 C).
\]
Here $k\le n-2$ so even $A_1,\ldots,A_k,B,C$ can be taken as
distinct coordinates, giving $3k+D_k$ independent cubics.

The optional special space comes from a collision within one
product. In any degree $d\ge4$ the product $A^2(A+\tau x)U$,
with $U$ a product of $d-3$ general letters, gives the trace $\bar A^2T(\bar A\bar U)$.
The difference of the lifts with factors $A(A+\tau x)$ and $A^2$,
divided by $\tau x$, and the omissions at the letters of $U$ give
in the limit
\[
 AU V+\langle A^3 U/L:L\mid U\rangle\ \subseteq\ T(A^2U).
\]
Reduction modulo each $L$ separates the last columns from one
another and from $AU V$. The dimension is $n+d-3$, at a loss of
$(d-3)(n-2)$ in the containing tangent. Here $U=C$ gives
$AC V+\langle A^3\rangle$ of dimension $n+1$ at loss $n-2$.
We write $\epsilon=1$ when one of the $f$ products is so specialized.

The trace therefore has $f-\sum g-\epsilon$ ordinary spaces,
$r-f$ multipliers, groups $g$, and the optional special space.
Its excess $\delta$ over $N(m,4)$ is required to lie between zero
and $E=r(3n-2)-N(n,4)$. For the cubic residual we need independence of $r-f+\epsilon$
ordinary cubics and the $W_k$. This follows, according to the list,
from successive applications of \eqref{eq:insert}, the cubic tests
after enlargement, or a direct matrix calculation. Undoing the
optional enlargement costs $n-2$ when it occurs. We can now insert
the $3(f-\sum g-\epsilon)$ remaining free cofactors in a fixed
quotient. Before truncation at the ambient dimension the charge is
\[
 (2n-1)(r-f+\epsilon)+3(f-\epsilon)+\sum_{k\in g}D_k
       -(n-2)\epsilon=N(n,3)+E-\delta .
\]
Thus the trace and residual bounds give the required rank.

For $5\le n\le8$ we use direct matrices. For $9\le n\le413$ the
preceding cuts settle both critical orders. In this calculation
\code{qroot} writes the required loss as a sum of $D_k$'s only to
select the groups. The recursion in \code{qscan} decreases degree
or dimension, and each matrix required by a successful choice is
verified. Propagation applies for $n\ge414$. Together with the
lower-dimensional cases this proves Theorem~\ref{thm:quartic}.

\section{Exact rank certificates}\label{sec:matrix}

The preceding reductions end either in a dimension inequality or in
a request for a lower bound on a concrete list of spaces. For the
latter we use monomial coefficients in the ordinary symmetric algebra.
A minor nonzero modulo a prime lifts to a nonzero integer minor
of the same polynomial generators with integer coefficients. Hence
the rank lower bound holds in characteristic zero. Each fixed seed
merely selects coordinates for a witness. The proof uses exact
modular elimination, with no probabilistic inference. A smaller
modular rank gives no upper bound in characteristic zero.

\begin{itemize}
\item For an ordinary tangent we omit one labelled factor at a time
  from the product. We multiply the first cofactor by every variable
  and the others by every variable except the initial one. Since
  every linear form has initial coefficient one, the omitted columns
  can be recovered using $F$. In \code{critical\_matrix} the nine
  quaternary formats tested directly are
  $(d,s)=(4,3),(7,3),(7,6),(9,7),(9,8),(11,9),(14,13),(15,14),(16,15)$.
  The program enumerates all fourteen partitions in these formats,
  with prime $8191$.
\item On a line the generators are $L^{e-1-j}A^j V$, $0\le j<l$,
  in degree $e$, with initial coefficients of $L,A$ equal to one
  and zero. For $j>0$ multiplying the preceding term by $A$ lets
  us omit the initial variable. The routine \code{line\_matrix}
  uses $7$ or $31$. In a projected
  pure state with $s>e$, a collinear limit maps onto $J_e$ by
  choosing $L$ outside all preceding kernels. At each differentiation
  below length $s$ the full line space maps onto the next full line
  space, by the monomial calculation. Only a filling count is taken
  from this test when $s>e$. For $s\le e$ successful prefix ranks
  give both critical counts.
\item For the quartic argument, \code{quartic\_witness} uses the
  generators required by each terminal list, or the ordinary cubics
  together with the displayed $W_k$. The special quartic space is
  handled by the preceding reductions and is absent from the direct
  quartic matrices. Over the field of order seven the program checks
  $33$ distinct requests, including the low dimensions, and accepts
  only the full requested rank.
\end{itemize}

All three routines encode monomials by addition of variable keys
$(e+1)^i$ in degree $e$, which is injective by base expansion. They
perform column elimination with a highest nonzero pivot, using packed
integers. For $p=2^b-1$ use slots of width $2b+1$. The largest
pre-reduction digit is at most $(p-1)+ (p-1)^2<p^2$. Thus no carry
reaches another slot. Replacing a digit by the sum of its low $b$
bits and the remaining bits preserves its residue. After one fold
the digit is at most $2p-1$, and after two at most $p$. A final
subtraction at $p$ normalizes it. The pivot assertions check that
each eliminating operation removes the leading slot. The procedure
is exact integer arithmetic throughout.

\section{Refinements of the insertion bounds}\label{sec:refine}

The line matrices have another use in the insertion argument.
If several kinds of prescribed columns can be realized inside
members of the same family of limiting spaces, it suffices for
independence to treat that larger list. We can then use either a
line matrix or the triangular bound of Corollary~\ref{cor:room}.
The point in each application is to respect the incidences imposed
by the trace.

\begin{enumerate}
\item In a pure projected state of degree $e\ge s$, collinear limits
   realize general $J_s$ spaces. The one-family insertion and spanning
   bounds thus give the counts
   $\lceil(N(n,e)-q(q-1)/2)/q\rceil$ and
   $\lceil(N(n,e)+q(q-1)/2)/q\rceil$, respectively, with the first
   count taken to be zero if negative. A successful line matrix
   also gives allowance zero for a projected quaternary format,
   even when the ordinary proof requires direct matrices.
\item At the first cut we can test the nonfree images by collinear
   limits in one list of $J_s$ spaces in degree $d-1$, using
   $J_{s-1}\subset J_s$ on the same flag. For $c$ prescribed transverse
   supports and $h$ horizontal planes the dimension to fit in $H$
   is $2h+c[s<d-1]$. Indeed, if $s=d-1$ the space depends only on
   the plane, so a transverse support can be marked at its intersection
   with the hyperplane afterwards. Otherwise the support is fixed.
   For general flags the required planes and fixed points span the
   indicated dimension whenever it is at most $m=n-1$. A general
   hyperplane through them avoids the unrestricted supports and
   is transverse to the $c$ designated lines. A common change of
   basis sends it to $H$. Independence passes to the required
   subspaces. For $h=0$ this allows $c=u+v\le m$, or arbitrary
   $c$ if $s=d-1$. The second image is tested separately.

   In \code{extend} we may also use just $a+v$ members of the one
   family if $v\le m$ or $s=d-1$, followed by \eqref{eq:insert} for
   the $u$ remaining members. The original test remains available.
   These choices can lead to different intermediate counts of double
   points. The routine
   \code{frontier} keeps several such counts, adjoining the pure power
   starting point at every step. A consecutive sequence of successes
   with $j=0$ reaching \eqref{eq:tail} certifies the interval from its \emph{first}
   dimension, even if the next step used a different valid predecessor.
\item For $e\ge3$ we may take $\lfloor n/2\rfloor$ coordinate lines
   on disjoint pairs of variables, with one coordinate of each pair
   in $K$. Every monomial involves at least $e-1$ variables counted
   with multiplicity from its own pair. This is impossible for two
   disjoint pairs, giving a further independence bound in
   \code{line\_budget}.

   At the initial trace, extra double points and binary jets can
   each be included in a fresh collinear limit. This argument
   requires independence of the enlarged list of $J_s$ spaces
   themselves. The test in \code{jet\_fit} uses the line-family
   insertion bound or a line matrix, since ordinary independence
   alone does not justify the specialization. For spanning, the
   ordinary blocks alone may suffice. If the extra entries are
   all double points we can also specialize them to the hyperplane
   at infinity for \code{edgecap} when the line bound permits.
\end{enumerate}

\section{The completely decomposable endpoint}\label{sec:split}

For $(1^d)$ every factor can serve as the cutting linear form.
The difficulty is numerical. In a restriction to $m$ variables,
moving one tangent onto the cut changes its trace dimension from
$1+d(m-1)$ to $m$, a jump of $(m-1)(d-1)$. Near a critical order
the available discrepancy may be zero. We arrange for selected
groups of tangents to share trace columns and recover their
differences in the residual. Groups transferring four and eleven
dimensions allow a precise adjustment because $4$ and $11$ are coprime.

We give the restriction argument of our split companion~\cite{PW}
in full, including the estimates and finite tests. We follow the
archived text at the ternary endpoint, where the twelve successive
cuts will also serve in the finite induction. Write $S_t=1+d(t-1)$
at the original degree $d$ and $S(t,i)=1+i(t-1)$ otherwise.
Factors are labelled and distinct unless a specialization is
indicated. In view of the preceding cases we may assume $n\ge5$
and $d\ge4$.

\subsection{Restriction and the trace discrepancy}

Reduction modulo $x$ takes us from $t$ variables to $m=t-1$
on the trace. Let $B(P)=PV$ for a product of degree $d-1$.
A tangent off the cut gives a tangent on the trace and its $d$
cofactors in the residual, whereas $T(xP)$ gives $B(\bar P)$ and
$T(P)$ respectively. Similarly, an off-cut $B(P)$ gives a multiplier
and the single residual column $P$, while $B(xJ)$ goes entirely
into $B(J)$ in the residual. These descriptions follow by lifting
the generators and dividing multiples of $x$ by $x$. As in the
quartic case, we first establish the rank of the nonfree residual
columns and then insert the free ones.

For $RLA V,R(L+cx)B V$ with $\deg R=d-3$ the paired trace is
$Z=\overline{RL}\langle\bar A,\bar B\rangle(V/\langle x\rangle)$,
of charge $2m-1$. As in \sect{sec:quartic}, the two omissions and
the difference divided by $cx$ give $RLA,RLB,RAB$ in the limit.
They are free together as three labelled cofactors of $RLAB$.
Indeed any fixed list of at most three independent functionals
already has full row rank on this triple, hence remains independent
after contraction by a general $R$.
Two products sharing all but two factors are also free, since
we can specialize them to share one more factor and apply the
sublist assertion. A later cut of $Z$ at one of its final two
letters gives one multiplier on each side.

\subsubsection*{Four common columns for each pair of tangents}

Here the private quadratics are $P_i=A_iB_i$. A group $G_k$
consists of tangents at $UP_i$ with $\deg U=d-2$, and $H_k$
of multipliers $B(UP_i)$ with $\deg U=d-3$. For $t\ge2k$ the
lemma on tangents with a common product in \sect{sec:quartic}
with $\nu=2$ gives the charges
\[
 kS_t-4\binom{k}{2},\qquad kt .
\]
For $H_2$ coprimality suffices even in two variables. Cutting
$G_k$ at a common letter gives $H_k$ on the trace and the shorter
$G_k$ in the residual. Cutting $H_k$ at a common letter leaves
only the shorter $H_k$ in the residual. At degree three its
members are ordinary multipliers. Keeping $H_2$ off the cut gives
the same trace type and the free pair just proved.

For the first trace we write $U=zH$. The four products $M$
of one letter from each of $P_i,P_j$ give the four columns $HM$
in the lemma. Together with the omissions they form $W_k$ of
dimension $kd+4\binom{k}{2}$ in degree $d-1$. All its parameters
are unrestricted. The proof applies also after projection to at
least $2k$ variables, including the case of just $2k-1$ variables
modulo $z$. The inclusion in the tangent group at $HP_i$ lets us
test independence on the larger list.

\subsubsection*{An adjustment by eleven dimensions}

Groups of private pairs can change the trace charge only by multiples
of four. A second adjustment comes from three private cubics
$abc,agh,bgf$ with common product $U$. Their tangent group has
charge $3S_t-11$ and
their multiplier group has charge $3t$ for $t\ge4$. In the core take
$a,b,g$ as coordinates. The terms $abV,agV,bgV$ have rank $3t-2$.
Modulo them, the terms containing just one of these three coordinates
give three separate contributions of $2(t-2)-1$ each. For example
for $a$ use $acV,ahV$ after suppressing $b,g$. The three cubics
have independent linear multiples even in three variables. Reduction
modulo $a,b,g$ forces the respective coefficients of $abc,agh,bgf$
to be multiples of $g,b,a$, and $c,h,f$ are independent. This proves
the charge after adding $3(t-1)$ for each common factor as above.

The cubic group is needed on the first trace only for $n\ge6$,
$d\ge5$. These bounds leave at least five variables on the trace
and two common letters. On two such letters we take the displacement patterns
$(0,1,2)$ and $(0,2,1)$ in the three products, using either for the
rest. For products $1,2$ take differences as above at the monomials
$abg,abh,acg,ach$, for $1,3$ at $abg,abf,bcg,bcf$, and for $2,3$
at $agf,bgh,ghf$. After division by $\tau x$ and passage to the
limit $\tau\to0$, each difference gives its monomial times the
sum of $U/u$ over common letters $u$, weighted by the corresponding
displacement differences. Reduction
modulo each $u$ separates the distinct squarefree cubics including
the cores by the same multilinearity argument in at least five
variables. The repeated $abg$ has coefficient rows $(-1,-2),(-2,-1)$,
which are independent. The other omissions after cancelling $U$
are nine distinct squarefree quadratics. Thus the limiting residual
has charge $3d+11$. The next two cuts at common factors act just as
for the quadratic groups.

\subsection{A repeated factor in the trace}

We can also change the trace charge within a single summand.
Suppose $u+1$ of its letters lie in the plane $P=\langle A,x\rangle$
and have the form $A+c_i x$, with product $J$, where $1\le u\le d-2$.
Let $F$ be the product of the other letters. The chosen letters all
coincide on the trace, which becomes $E_u=\bar A^u T(\bar A\bar F)$
of charge $S(m,d-u)$. The residual contains
\[
 F S^{u-1}P\,V+\langle (F/L)J:L\mid F\rangle
\]
since the omissions of $J$ span $S^uP$. Reduction at each $L$
gives dimension $S(t,u)+d-u-1$. The list is contained in the
tangent to $F$ times any $u$ of the letters of $J$. For $u=1,2$
this tangent can be general after a change of frame, choosing $x$
along the difference of two rescaled letters for $u=2$. For $u>2$
specialize $F$ to distinct other directions in $P$. The reductions
still work and the residual is contained in $Y_{d-1}=S^{d-2}P\,V$.

On a subsequent cut of $E_u$ we may use $A$ itself as the
cutting direction. The trace then vanishes, leaving
$A^{u-1}T(AF)$ in the residual. This is an ordinary tangent for
$u=1$. Otherwise the same specialization places it in $Y_{d-1}$
without reducing its dimension.

For $Y_d$ we take the plane through the cutting direction. Its
trace is a power multiplier $B^*$ and its residual is $Y_{d-1}$.
When the base of a $B^*$ is the cutting direction, only a lower
power multiplier remains, in the residual.

There is at most one exceptional entry in each list. Hence a common
change of frame can impose the one constraint on a containing plane,
factor or base, since the other residual families have unrestricted
invariant parameters. We deduct the actual dimension difference
for each enlargement before inserting free columns.

\subsubsection*{Binary traces and cubic residuals}

In a binary trace the multiplier, the paired multiplier, and a
linked pair $H_2$ have dimensions $2,3,4$ respectively. For the last
use coprime binary quadratics. Each of these can specialize to
$L^{d-j+1} S^{j-1}\mathbb C^2$ at a separate point for the
corresponding dimension $j$. Binary Hermite interpolation gives
maximal rank. This proves the binary test in the recursion, including
the two trace columns from every ternary tangent put on the cut.

For a cubic group $G_k$ the calculation in \sect{sec:quartic}
with $\nu=2$ gives $k$ trace multipliers and a quadratic residual
of dimension $2kn-\binom{2k}{2}$. The other $G_j$ give their
trace groups and $3j$ omissions each. The program checks
$\sum(2j+1)\le n-2k$ for these groups. With no groups we may cut
a single $Y$ or $B^*$ as above, contributing $2n-1$ or $n$ to the
residual. In both tests free omissions follow the nonfree columns,
and quadratic room and trace independence are checked separately.

\subsection{An estimate for the unbounded ranges}

Outside a finite range only the first trace need have a discrepancy.
To make each subsequent trace exact we must keep the members of
each linked group together and leave enough room for the nonfree
spaces in each residual.

\subsubsection*{Growth of the ambient dimensions}

For $4\le d<6000$ let $w\ge5$ be the least integer coprime to $d$
with $P_w=N(w,d)/w\ge50d^2(w+1)^2$. Such a $w$ exists by
polynomial growth. In this range we start at $n\ge4w+2$ and
descend to $w$. For $d\ge6000$ we can start at any $n\ge5$ and
descend to three. Let $P_i=N(i,d)/i$, $A_i=P_i/d$. At every
cut $t\to m=t-1$ with $m\ge4$,
\[
 P_t/P_m=1+(d-1)/t,\qquad
 P_m\ge10d^2t^2,\qquad P_m\ge50d^2t^2\text{ if }m\ge5 .
\]
It suffices to check the inequalities at the starting point $w$
or at the two corners $d=6000$, $m=4,5$. Indeed, the ratios of
$P_m/(d^2(m+1)^2)$ when increasing $m,d$ are
$(m+d)(m+1)/(m+2)^2$ and $(m+d)d^2/(d+1)^3$, both at least one
for $m,d\ge4$.

\subsubsection*{The discrepancy at the first cut}

At either critical order $r$ the total excess is $E=rS_n-N(n,d)$.
Let $m=n-1$ and $L=(m-1)(d-1)$. With $a$ tangents off the cut
and the rest on it, the unadjusted trace charge is $mr+La$.
Without grouping, an exact trace would require $a=z=(N(m,d)-mr)/L$,
which need not be integral. For $n\ge6,d\ge5$, at most three cubic groups
suffice to prescribe the excess modulo four.
To afford all three we set $a=\lceil z+33/L\rceil$. The excess
$\Delta$ then lies in $[33,L+33)$. There is a unique $0\le q\le3$
with $11q\equiv\Delta\pmod4$, and $p=(\Delta-11q)/4$ is nonnegative.
Thus $p$ quadratic pairs and $q$ cubic groups give an exact trace.

When $n=5$ or $d=4$ we use only the adjustment by fours. With
$a=\lceil z\rceil$ we round the excess to a multiple of four,
downwards for $E>0$ and upwards for $E<0$. The rounding error is
harmless because $|E|>3$. To see this, in these two cases we have
\[
 6144N(n,d)=(S_n+3)(S_n+7)(S_n+11)(S_n+15).
\]
If $|E|\le3$, then $S_n$ divides the nonzero integer $6144E+3465$ of absolute
value at most 21897, impossible since $S_n>21897$ by $d\ge6000$ or $w(4)=19197$.
Thus in every case the trace discrepancy $e_m$ is between zero and
$E$ and $|e_m|\le3$.

We must still check that the requisite groups fit among the
off-cut tangents and that their residual columns are independent.
There are $\gamma=2p+3q\le(L+33)/2$ linked members. Substitution
gives $z=(1-1/(dm+1))A_m-(m/L)(r-N(n,d)/S_n)$, so $a$ differs
from $(1-1/(dm+1))A_m$ by at most three. The bound on $P_m$ gives
$\gamma\le a\le A_m$ and $a\le r$, using
$N(n,d)/S_n-mP_m/(dm+1)=dP_m/(dm+1)$.
The room in the residual after counting the $r-a$ ordinary tangents
and the groups of sizes $2d+4,3d+11$ is
\[
 d(a-\gamma)-E+e_m\ge
 (1-1/(dm+1))P_m-3d-d(L+33)/2-dn-3\ge P_m/2.
\]
Since this exceeds $(dn)^2$ and each size is at most $dn$,
\eqref{eq:insert} gives independence before the free cofactors are added.

\subsubsection*{Exact traces at the subsequent cuts}

In passing from $n-1$ to $n-2$ variables we cut all linked
tangents at a common letter of each group. For $n\ge6$ we cut
all resulting linked multipliers at a second common letter in
the next step. For $n=5$ the remaining pairs reach the ternary
endpoint, where we use the twelve binary cuts below.

Starting with $a_{n-1}=a$, $b_{n-1}=r-a$, we count all tangent
and multiplier members, including the linked ones. In the current
dimension $t$ the counts satisfy
\[
 S_t a_t+t b_t=N(t,d)+\Delta_t+e_t ,
\]
where the last two terms vanish below $n-1$ and $\Delta_{n-1}$
is the actual loss $4p+11q$. We choose the new tangent count so
that the corresponding multiplier count is integral and the new
trace has zero discrepancy.

In each next dimension $m\ge4$ let $H_m=1$ for $d\ge6000$ and
$H_m=\min(1,4(1-w/m)/3)$ otherwise. We take $a_m$ to be the
largest integer at most $H_m A_m$ with
$(d-1)a_m\equiv-N(m,d)\pmod m$. The exact equality then determines
$b_m$. The congruence is soluble by $dN(m,d)=mN(m+1,d-1)$, since
$\gcd(m,d-1)$ is coprime to $d$. Rounding costs less than $m$.
At $w$ this gives $a_w=0$ by coprimality. Above $w$, $H_m\ge1/m$,
so both counts are nonnegative. In dimension three the same
congruence with cap twelve gives $10\le a_3\le12$.

To pass from $t$ to $m=t-1\ge3$ we cut $k=a_t-a_m$ tangent
members. Each gives one multiplier on the trace, so we must
also cut $j=b_t+k-b_m$ multiplier members. We need $0\le k\le a_t$
and $0\le j\le b_t$. The group constraints are $k\ge\gamma$ at
$t=n-1$ and, for $n\ge6$, $j\ge\gamma$ at $t=n-2$.

We have $k\le a_t$ since $a_m\ge0$, and $j\le b_t$ since
\[
 b_t-j=P_m-a_t-\frac{(d-1)(m-1)}m a_m\ge A_m(d-1)/(mt).
\]
For the lower bounds suppose first that $m\ge4$ and write
$h_i=a_i/A_i$. At the first group removal $h_t\ge1-2/(dt+1)$.
Subsequently
$(1+(d-1)/t)H_t-H_m\ge1/t$ by monotonicity if $H_t\ge1/3$,
and by $H_t-H_m=(4/3-H_t)/m$ otherwise. Hence $k\ge A_m/t-t$.
For $j$ substitution gives
\[
 j=(d-1)A_m\left(\frac dt-\frac mt(1+(d-1)/t)h_t+
                   (1-1/m)h_m\right)+(\Delta_t+e_t)/t .
\]
Before rounding, replacing $h_t$ by $H_t$ and using
$H_t-H_m\le(4/3-H_t)/m$ shows that $t$ times the expression
in parentheses is bounded below by
$d(1-H_t)+(1-1/m)H_t-(1-1/m^2)(4/3-H_t)\ge5/12$.
The last inequality follows by checking the two endpoints.
Thus $j\ge(d-1)(5A_m/(12t)-m)-3/t$. For $m\ge4$ both lower bounds
exceed $dt$, enough for the linked members at the indicated cuts.

For $m=3$ we have $d\ge6000$ and $a_3\le12$. The bound for
$b_t-j$ still holds, and $k\ge A_4/2-12$,
$j\ge(d-1)A_4/4-1-P_3$. Both lower bounds exceed $4d$.
When $n=5$, the groups on this ternary trace are $p$ pairs of
multipliers, with $p\le d$.

We can now verify independence in the residual. Its nonfree part
has $k$ tangent and $j$ multiplier members with the specified
groups. The codimension left before inserting the free columns is
\[
 da_m+b_t-j-e_t=P_m-a_t+(1+(d-1)/m)a_m-e_t
 \ge(1-1/d-1/t)P_m-3\ge P_m/3 .
\]
For $m\ge5$ the individual spaces have size at most $3dt$, so
\eqref{eq:insert} applies. At $m=3,4$ we use the larger codimension
available if we insert the tangents and tangent groups first.
Their total cost is at most $(t-1)P_t$. Subtracting from the
residual dimension leaves at least
$(1-t(t-1)/(t+d-1))P_t>0.9P_t>(3dt)^2$ by $P_4\ge d^3/24$,
$P_5\ge d^4/120$. For the multipliers use $P_m/3>(3t)(3dt)$,
since $P_3\ge d^2/6$. This proves independence before free insertions.
The pure multiplier endpoint at $w$ follows by specializing to powers
and applying Alexander--Hirschowitz.

\subsubsection*{Twelve cuts in three variables}

At the ternary endpoint we must remove any remaining linked
pairs while keeping every binary trace exact. We use the twelve
cuts of Proposition~6.1 in the archived text of~\cite{PW}, since
their counts apply also in the finite induction below. The
ten-cut variant in the revised text is not needed here.

For $d\ge100$ the exact list under consideration has at most
twelve tangents and at most $d$ linked pairs of multipliers. At
each degree $i=d,\ldots,d-11$ we put all $a_3$ tangents on the cut
and leave $h=\lfloor(i+2)/2\rfloor-a_3$ multiplier members off.
If $i$ is even, two unlinked members form a paired trace $Z$ and
we set $z=1$. Otherwise $z=0$. The other $h-2z$ places accommodate
as many old whole pairs as possible, up to $\lfloor(h-2z)/2\rfloor$.
The binary trace charge is $2(a_3+h)-z=i+1$. We defer the $h+z$
free columns in the residual.

There are enough unlinked members for all twelve steps. Initially
their number is at least
$(N(3,d)-12(2d+1))/3-2d\ge12(d/2+1)$.
Since $d/2-17\le h\le d/2+1$, at least $d/4-10$ pairs can be removed
per step unless fewer remain. Thus none remain at the end. The
accumulated room is at least $12(d/2-17)>2S(3,d-12)$. The ternary
theorem gives independence for the remaining tangents, and this
room suffices for the remaining multipliers by \eqref{eq:insert}.
Restoring the deferred columns in reverse order proves independence
of the original list. This finishes the unbounded split
argument.

\subsection{The finite split induction}

In the remaining range $4\le d<6000$, $5\le n<4w+2$, there are
two ways to complete the argument. We first seek the same exact
counts as above. When these do not suffice we keep the individual
groups in both the trace and the residual and induct on $n+d$.

Starting with a pure power or ternary calculation, we obtain exact
tangent and multiplier counts in increasing dimension. At either
critical order the first trace discrepancy must lie between zero
and $E$. The function \code{step} in \code{verify\_split} checks
the counts $k,j$ and the availability of the linked tangents on
the next cut. For $n\ge6$ it checks the following cut with the
linked multipliers. For $n=5$ any remaining pairs are tested
by the twelve-cut ternary construction.

In the residual tests of \code{fits} the first nonempty batch
comes from one family of $k_0$-planes. By Corollary~\ref{cor:room}
codimension greater than $\binom{k_0}{2}$ before its last insertion
suffices. Subsequent batches use \eqref{eq:insert}, with $M_0$ the
largest individual dimension through the current batch. These tests
settle $192\,836$ of $193\,668$ formats.

For the more general induction a list consists
of counts of ordinary tangents, multipliers, paired multipliers,
the group sizes for $G,H,W$, and at most one of $E_u,Y,B^*$.
At the root we leave $f$ tangents off the cut, some grouped, with at
most one multiple projection. A grouped trace member costs its ordinary charge
less the indicated group loss. The multiple projection subtracts
$u(m-1)$ from the trace. The residual is the on-cut tangent list
plus the difference groups and the indicated enlargement, followed
by the free cofactors of unlinked ordinary off-cut tangents.
On subsequent cuts the same rules apply member by member. Groups
$W$ may pass to the trace with their full charge, or be enlarged
to $G$ in an independent list. This last operation removes all $W$
without creating new ones at the same degree and dimension. Every
other step decreases degree or dimension.

The two requirements on a cut are conservation of the total charge
and attainment of the desired rank after truncating each part to
its ambient dimension. For input charge $c$, trace charge $c_T$,
enlarged residual charge $c_R$, dimension loss $D$ on undoing the
enlargement and free charge $F$, the identities checked by
\code{decode} are
\[
 c_T+c_R-D+F=c,\quad
 \min(c_T,N(m,d))+\min(c_R-D+F,N(n,d-1))=\min(c,N(n,d)).
\]
The enlarged residual must itself be independent. The binary and
cubic tests use the rules derived above. Additional terminal tests
are insertion, specialization of multipliers to powers, and containment
of each multiplier in a fresh tangent. A pure ordinary rank is
invoked only strictly below the root, where it is covered by the
induction hypothesis. Thus no root rank is used in its own proof.

The two calculations overlap in the three formats
$(n,d)=(6,53),(6,55),(6,59)$. The second checks $1\,628$ critical
orders and $73\,216$ distinct auxiliary states, with $150$ terminal
matrices. Of these, 47 use the prime 8191, 102 use binary coefficients
and binary elimination, and one uses the field with eight elements.

Two of the perfect cases illustrate how symmetry reduces the matrix
size. Both have $N=4368$, $r=78$ and one-block charge 56. We apply
the character decomposition \eqref{eq:characters} below to the
actual product tangents, with $M=3$ and $w_i=i$
modulo three. The 26 representative products contribute to three
characters of dimension 1456 each. Indeed cyclically relabelling the
variables shifts the character by $d$ modulo three, since $3$
divides $n$ and does not divide $d$. It therefore suffices to
project the $26\cdot56$ dimensions of the representatives to each
character. At $(n,d)=(12,5)$,
\code{binary} checks ranks 1456 at seeds $3,5,10$ for the three characters
in order. At $(6,11)$, \code{octal\_ranks} uses seed 3 for each. The
generators before projection are the products omitting one letter
times all variables. By the nonempty-open intersection argument
in \eqref{eq:characters} these tests prove both perfect cases.

For the last field use $\mathbb F_2[v]/(v^3+v+1)$, a field since
the cubic has no binary root. The leading-coefficient multiples of
each pivot are checked before elimination. Lifting the coefficients
to integer polynomials in $v$ gives a determinant nonzero modulo
$(2,v^3+v+1)$, hence nonzero in $\mathbb Z[v]$. A complex specialization
avoiding its roots suffices. These tests and the preceding inequalities
prove the all-ones endpoint without a preprint theorem input.

\section{One repeated factor of multiplicity two}\label{sec:square}

For $(2,1^{d-2})$ we can combine the two preceding restriction
arguments. A simple factor still serves as the cutting form, as
in the split case, while the square permits the paired specialization
of the mixed quartic. For $d\ge5$ this is the only partition of
length $d-1$, and its tangent has charge $q=Q_n=1+(d-1)(n-1)$.
We use the argument only where all the auxiliary ranks can be
established. Apart from a direct calculation at the root, the
inputs have smaller $n+d$.

\subsection{The common factors and the first trace}

Let $A^2$ be the square and $U$ a product of distinct letters.
As in the quartic case, sharing the simple factors costs one
dimension for each pair of tangents in a group. The table gives
the spaces that occur on restriction.

\begin{center}
\begin{tabularx}{\linewidth}{@{}lYcl@{}}
\toprule
Entry & Generators & Degree of $U$ & Charge\\
\midrule
$a$ & $T(A^2U)$ & $d-2$ & $q$\\
$b$ & $A^2UV$ & $d-3$ & $n$\\
$z$ & $A^2U\langle L,M\rangle V$ & $d-4$ & $2n-1$\\
$g$ of size $k$ & $\sum_{i=1}^k T(A_i^2U)$ & $d-2$ & $kq-D_k$\\
$h$ of size $k$ & $\sum_{i=1}^k A_i^2UV$ & $d-3$ & $kn$\\
$\epsilon=1$ & $A^2T(AU)$ & $d-3$ & $1+(d-2)(n-1)$\\
\bottomrule
\end{tabularx}
\end{center}

The common product is shared only within each group.
For $k<n$ the lemma on tangents with a common product in
\sect{sec:quartic} gives both group charges with $\nu=1$ and
$D_k=\binom{k}{2}$. The other entries of \code{sqcost} follow from
the syzygy calculation and the dimension of a plane times $V$.

On the first cut we set one simple factor equal to $x$ in $r-f$
ordinary products. Their traces are multipliers and their residuals
are ordinary tangents of degree $d-1$. For a group off the cut,
writing $U=BH$ gives the $(d-1)k+D_k$ independent columns of $W_k$
\[
 U A_i,\qquad (U/L)A_i^2\ (L\mid U),\qquad H A_iA_j\ (i<j).
\]
Thus \code{sqroot} can use \eqref{eq:insert} on these spaces or
prove independence of the containing groups at $A_i^2 H$.

One off-cut product may be $A^2(A+\tau x)U$, with $\deg U=d-3$.
The collision in \sect{sec:quartic} gives the special entry and
an $(n+d-3)$-dimensional residual inside $T(A^2U)$ at loss
$(d-3)(n-2)$. On the next cut of the special entry with $A=x$
the trace vanishes and division gives $xT(xU)=T(x^2U)$, an ordinary
lower tangent with one prescribed factor. The same single-direction
change of frame used above removes that constraint.

We record the trace by giving, in order, the numbers of ordinary
tangents, multipliers and paired multipliers, the two lists of group
sizes and the indicator for the special entry. The first trace is
therefore $(f-\sum g-\epsilon,r-f,0,g,\varnothing,\epsilon)$.
In the enlarged residual there are $k_0=r-f+\epsilon$ unlinked
ordinary tangents of charge $q'=1+(d-2)(n-1)$. If $E,\delta$
denote the original and trace excesses, respectively, then the
residual charge after undoing the optional enlargement and
including the free omissions is
\[
 q'k_0+(d-1)(f-\epsilon)+\sum_{k\in g}D_k-(d-3)(n-2)\epsilon
       =N(n,d-1)+E-\delta.
\]
The unlinked ordinary list at degree $d-1$ is used only when already
proved, or when the one-family room test suffices.

\subsection{Further restrictions and the end of the induction}

On a subsequent cut we keep $f$ ordinary entries and $j$ multipliers
off the cut, pairing $2l$ of the $j$ multipliers. In degree $d\ge5$
the pair $RLA V,R(L+tx)B V$ of \sect{sec:split} has $\deg R=d-3$
with a square in $R$. Its three residual columns are still labelled
cofactors of $RLAB$. In degree four we use the pair
$A^2 L V,(A+tx)^2 M V$ of \sect{sec:quartic} instead.
Each paired multiplier is cut at a
private letter and each group at a common letter. In particular
the tangent groups give multiplier groups on the trace, whose
entries are
\[
 (f,a-f+j-2l+z,l,\varnothing,g,0).
\]
The nonfree residual retains both kinds of groups and has entries
$(a-f+\epsilon,b-j+z,0,g,h,0)$, with all $h$ entries converted
to individual multipliers when $d=4$. The free charge is
$(d-1)f+j+l$. At each cut we check the signed trace discrepancy,
the residual capacity and the charge identity.

For cubic lists we require $n\ge6$ and use the cubic argument for
quartics or a verified matrix. A list of powers can be treated by
Alexander--Hirschowitz. We may also include each multiplier in a
fresh ordinary tangent, or use \eqref{eq:insert} to add multipliers
after a list of ordinary tangents already proved independent.

Each recursive step decreases $n+d$. An ordinary rank in a smaller
format must already be known, unless the one-family bound suffices
at the requested count. The search in \code{sqscan} leaves certain
initial formats to other arguments and avoids one auxiliary cubic
list. Neither omission is a rank assertion. For every matrix needed
in a successful deduction, \code{sqmatrix} forms the indicated
products with all variable multiples over $\mathbb F_7$ or
$\mathbb F_{31}$. The calculation visits 3,908 states and verifies
62 distinct terminal matrices.

\section{Cyclic actions with prescribed incidences}\label{sec:orbit}

The insertion arguments sometimes let us choose a hyperplane
through general supports after establishing independence. This
is no longer possible if too many supports must lie in the same
hyperplane. A cyclic orbit gives a special configuration with
the required incidences and at the same time splits the rank
calculation into smaller matrices. For $1\le s\le e$ we consider
\[
 J_s(L,A;e)=L^{e-s}S^{s-1}\langle L,A\rangle V
 \quad\text{in }S^eV.
\]
Each space has dimension $q=q_n(s)$. We seek independence with
specified supports $L$ in a fixed hyperplane $H$, even when their
number exceeds $n-1$.

\subsection{Projection to character spaces}

Fix an integer $M>0$ and weights $W=(w_0,\ldots,w_{n-1})$
modulo $M$, with $w_0=0$. Let $gX_i=\zeta^{w_i}X_i$ for a primitive
complex $M$th root of unity $\zeta$. Denote by $P_b$ the projection
onto monomials $X^\alpha$ of degree $e$ for which
$\sum_i w_i\alpha_i\equiv b\pmod M$. For any space $U\subset S^eV$
we have
\begin{equation}\label{eq:characters}
 \sum_{j=0}^{M-1}g^j U=\bigoplus_{b=0}^{M-1}P_b U,
 \qquad
 P_b=\frac1M\sum_{j=0}^{M-1}\zeta^{-bj}g^j.
\end{equation}
Indeed the projections are linear combinations of the powers, and
conversely $g^j=\sum_b\zeta^{bj}P_b$.

Let $U$ be the sum of $k$ representative spaces with parameters
indexed by $0\le a<k$,
\[
 L_a=\sum_i l_{ai}X_i,\qquad
 A_a=\sum_i l_{ai}y_{ai}X_i,\qquad
 l_{a0}=1,\quad y_{a0}=0,\quad l_{0i}=1 .
\]
All $l_{ai}$ are nonzero, and each $A_a$ is nonzero. If each
$P_b U$ has rank $kq$, then \eqref{eq:characters} gives $Mkq$ independent dimensions.
Thus the $Mk$ spaces $J_s(g^j L_a,g^j A_a;e)$ form a direct sum.
Any sublist may be retained. Each character may be tested at its
own representative parameters. The nonvanishing minors are
polynomial conditions on the same irreducible parameter space with
$l_{0i}=1$, so finitely many successful tests hold simultaneously
on a nonempty open set.

By retaining a sublist we can impose a common hyperplane condition
on selected supports.
For $i>0$ the hyperplane of forms with equal coefficients at $X_i$
and $X_0$ contains precisely $\gcd(M,w_i)$ of the $M$ indexed
supports $g^j L_0$, since the sole condition is $jw_i\equiv0\pmod M$.
Consequently we may require any $c\le\max_{i>0}\gcd(M,w_i)$
selected supports to lie in a common hyperplane. We choose these
$c$ members from the indicated indices, relabel and send the
hyperplane to $H$ by a common change of basis.

The only imposed condition here is incidence
of those supports. Unrestricted supports may be perturbed off $H$,
and directions at constrained supports made transverse to $H$,
without destroying independence. This follows by openness on the
product of the individual parameter spaces with the specified
incidences. The perturbations need no longer be a cyclic orbit.

The freedom to perturb matters in a derivative image. In the
independence test we can use a general $J_s$ with support outside
$H$ as the derivative of a collinear limit in degree $e+1$.
At a prescribed support we use the space already obtained by
the transverse specialization, enlarging $J_{s-1}$ to $J_s$ if
needed. We never differentiate a full collection of unperturbed
orbit representatives under an assumption that all its supports
avoid $H$.

\subsection{The matrices within a character}

For one representative, suppressing the index $a$, a convenient
choice of $q$ columns is
\[
 L^e,\qquad e\, l_i X_i [z^j](L+zA)^{e-1}
 \quad(1\le i<n,\ 0\le j<s).
\]
All but the first column are nonzero scalar multiples of
$X_i L^{e-1-j}A^j$. The $X_0$ multiple at $j=0$ follows from
$L^e$ and the other variable multiples. For $j>0$ it follows
inductively from $L\cdot L^{e-1-j}A^j=A\cdot L^{e-j}A^{j-1}$,
since $A$ has no $X_0$ term. Thus the columns span $J_s$.

To express the entries as integer polynomials in the representative
parameters, we divide each row by $\binom{e}{\alpha}$ over the
complex numbers. With $f=\prod_i l_i^{\alpha_i}$ the normalized
entries are
\begin{equation}\label{eq:entries}
 f,\qquad
 f\alpha_i [z^j]\frac{\prod_h(1+y_hz)^{\alpha_h}}{1+y_i z}.
\end{equation}
An entry with $\alpha_i=0$ is zero. Equation \eqref{eq:entries} follows by
expanding the multinomial for the monomial with one $X_i$ removed.
Equivalently the coefficients of the quotient are obtained by
the recurrence $c_j=f\alpha_i B_j-y_i c_{j-1}$, starting at
$c_{-1}=0$, with $B_j=[z^j]\prod_h(1+y_hz)^{\alpha_h}$.

The data in \code{ORBITS} are $(M,k,W,t)$ indexed by $(n,e,s)$.
The program enumerates the weakly increasing length-$e$ strings
of variable indices, hence every exponent exactly once. It groups
them by weight and tests \eqref{eq:entries} using one representative list for
each seed from $1$ to $t$ as needed. Only a previously unsuccessful
character is retried. The function \code{jet\_rows} specifies the coefficients
and \code{rank31} performs elimination by the packed-integer rule.
All these degrees are less than 31. Equivalently, one can regard
\eqref{eq:entries} directly as a matrix of integer polynomials and lift the
successful minors. There is no need for a primitive $M$th root in
the finite field. All uses of \eqref{eq:characters} are over $\mathbb C$.

There are 90 cyclic jet certificates with 9,180 character spaces.
The largest cyclic character block among these jet certificates
has 295 rows and 294 columns. Two certificates
apply directly at the original degree with $M=17$ and
$W=(0,1,\ldots,n-1)$.

\begin{itemize}
\item At $(n,d,s)=(5,15,14)$, take $k=4$. Each of the 17 characters
  has 228 rows, exactly $4\cdot57$. This proves the perfect order
  $68$.
\item At $(7,9,8)$, take $k=6$. Ten characters have 294 rows and seven
  have 295. Each attains $6\cdot49=294$. This proves independence
  at order 102. Order 103 uses the cut below.
\end{itemize}

These numerical assertions concern collinear limits. Each original
partition of length $s$ has the same limits, so all these lower
bounds transfer by minors.

\section{Simultaneous specializations and cyclic tests}\label{sec:combine}

The cyclic construction provides independent spaces with prescribed
incidences. It remains to choose the incidences so that the trace
has the right dimension. At a critical order the total discrepancy
can be zero even when no whole number of ordinary blocks fills the
trace exactly. A moving transverse block contributes one trace
dimension and a horizontal motion contributes $s$. We can combine
the two if we keep the trace data in the induction and impose the
resulting conditions on lines separately in the first image.

\subsection{Several simultaneous motions}

Because a trace can acquire both double points and binary jets, we
allow these from the outset. A state $(n,d,s,r,b,j)$ asks for rank
\[
 X=\min\{N(n,d),rq_n(s)+nb+sj\}
\]
from $r$ ordinary tangents, $b$ general spaces $L^{d-1}V$ and $j$
general jets $\langle L^{d-i}B^i:0\le i<s\rangle$. Parameters of
different entries are independent. For $d>s\ge3$ we use the notation
\[
 \begin{gathered}
 m=n-1,\qquad p=q_m(s),\qquad q=q_n(s),\\
 M=N(m,d),\qquad R=N(n,d-1),\qquad E=rq+nb+sj-M-R .
 \end{gathered}
\]
Here $M$ denotes the trace dimension. We reserve $m_0$ for a
cyclic order.

The five choices of \eqref{eq:cut} give $r=f+u+v+h+a$. All $b$
double points have their supports in $H$ and all $j$ given jets
have their whole planes there. Each horizontal motion has its own
independently chosen plane in $H$. The simultaneous cancellation
preceding \eqref{eq:cut} applies to their combined trace with the
moving transverse powers. Only the pencil test requires $h\le1$.

We record the trace charge, the charge of the enlarged first
image before free insertions, and the number of free columns.
Once we undo the enlargements, the three contributions must add
up to the original charge. In the order just given they are
\[
 T=fp+m(b+u)+s(j+h)+v,\qquad
 A=q(a+v+h)+(q-m)u,\qquad F=sf+b .
\]
\begin{proposition}\label{prop:finalcut}
The state has rank $X$ under the following four conditions.

\begin{enumerate}
\item The integers are nonnegative and
   $\min(0,E)\le T-M\le\max(0,E)$.
\item The state $(m,d,s,f,b+u,j+h)$ has maximal rank. Then $v$
   further general powers give trace rank $\min(T,M)$.
\item The $a$ unrestricted blocks alone span $S^{d-2}V$ after
   two differentiations. The test uses the upper count from
   \code{purecaps} with the two equal covectors.
\item The first images, before adding the $F$ free columns and with
   the moving blocks enlarged as in \eqref{eq:cut}, are independent with
   total charge $A$. In this test enlarge the $v$ moving transverse
   hyperplanes and the $h$ horizontal spaces to full $J_s$ spaces
   in $V$. Their supports must satisfy the indicated incidences.
\end{enumerate}

\end{proposition}
\begin{proof}
It suffices to see that truncating the trace and the first image
separately loses no more than truncating their sum. Undoing the
enlargements in condition 4 leaves at least $A-v-sh$ dimensions.
By condition 3 the second term in the minimum of \eqref{eq:free} is $N(m,d-1)+N(n,d-2)=R$, so the $sf$
cofactors and $b$ simple powers can be inserted up to capacity.
Together with the trace this gives
\begin{equation}\label{eq:account}
 \min(T,M)+\min(R,A-v-sh+F)=X,\qquad
 T+A-v-sh+F=rq+nb+sj.
\end{equation}
Indeed, the two discrepancies are $T-M$ and $E-(T-M)$. Condition 1
makes them both nonpositive or both nonnegative, so truncating
separately gives exactly $X$. The trace in condition 2 uses general
parameters in $H$. All the rank tests give open conditions on the same
irreducible parameter space. In particular the two images can be
tested at different specializations.
\end{proof}

\subsection{Independence in the first image}

The incidence required by a transverse block singles out one
point, whereas a horizontal motion requires a whole plane in the
hyperplane. Write $c=u+v$ for the number of prescribed transverse
supports and let $t_1=r-f$. We can use an independent list of
$t_1$ general $J_s$ spaces in degree $d-1$ directly if
\begin{equation}\label{eq:mobile}
 c+2h\le m\quad\text{or}\quad (s=d-1\ \text{and}\ 2h\le m).
\end{equation}
This is the dimension test of \sect{sec:refine}. In particular,
when $s=d-1$ only the horizontal planes constrain the choice of
hyperplane, even if we subsequently shorten $u$ of the transverse
blocks to $J_{s-1}$.

\begin{center}
\begin{tabularx}{\linewidth}{@{}lY@{}}
\toprule
Rule & Sufficient test for independence in the first image\\
\midrule
\code{pure} & $u=v=h=0$ and the projected independence count is at least $a$.\\
\code{pencil} & $h\le1$ and the count from \code{jetcaps} for $v+h$ lengths $s$ and $u$ lengths $s-1$ is at least $a$.\\
\code{margin} & Under \eqref{eq:mobile}, $R-(t_1-1)q>\binom q2$ suffices by Corollary~\ref{cor:room} for $J_s$.\\
\code{insert} & $h=0$ and $R-(t_1-1)q>q(q-1)$. The group is the stabilizer of $H$.\\
\code{orbit} & A cyclic certificate in degree $d-1$ has $m_0 k\ge t_1$, with incidences supplied by \eqref{eq:mobile} or the support calculation after \eqref{eq:characters}.\\
\bottomrule
\end{tabularx}
\end{center}

The last two tests can succeed even when \eqref{eq:mobile} fails.
For \code{insert}, collinear specialization and the one-family bound
first give independence of the $a$ unrestricted first images.
Their derivative is onto by condition 3 of Proposition~\ref{prop:finalcut}.
The stabilizer of $H$ preserves the covector up to a scalar and hence
preserves each family of first images. Thus \eqref{eq:insert} applies
successively to the $c$ general $J_s$ spaces supported on $H$.
The codimension is smallest just before the last insertion. We may
then discard the excess columns in the $u$ entries. For \code{orbit}
outside \eqref{eq:mobile}, the incidence calculation following
\eqref{eq:characters} applies when $h=0$ and
$\gcd(m_0,w_i)\ge c$ for some $i>0$, as required by the program.

\subsection{Terminal rules and the induction}

Of the three rank assertions in Proposition~\ref{prop:finalcut},
only the trace leads to another state of the same induction.
\[
 (n,d,s,r,b,j)\ \longleftarrow\
 \left\{\begin{array}{ll}
   \text{trace} & (n-1,d,s,f,b+u,j+h),\\
   \text{first image} & \text{independence in degree }d-1,\\
   \text{second image} & \text{spanning in degree }d-2.
 \end{array}\right.
\]
The last two rows use the projected bounds and matrix tests already
proved. Knowing the ordinary rank in lower degree would not suffice.

In four variables the induction ends with the four-variable
theorem or \code{four\_target} with the actual extra entries.
An ordinary state may use any format already established. For
double points alone, Alexander--Hirschowitz applies in degree at
least five. The two direct cyclic cases above are also terminal.

We may also use the projected bounds with no preceding derivatives,
as in the \code{caps} test. Here independence and spanning have
different consequences. If the ordinary entries span, the extra
entries can be ignored. An independence count for the ordinary
entries alone is used directly only when there are no extra
entries. With extras, the enlargement argument requires independence
of $r+b+j$ full $J_s$ spaces by insertion or a line matrix. Indeed,
a general double point or a length-$s$ jet is contained in such a
space with the same data.

The remaining small state $(6,6,5,17,3,0)$ uses 17 spaces $J_5$
and three $J_1$ in degree six. Formula \eqref{eq:entries}, with the indicated
individual lengths and no character partition, gives 460 independent
columns in 462 rows over $\mathbb F_{31}$. This is checked by
\code{check\_small}.

The procedure \code{check\_cuts} keeps a set of outstanding formats.
A terminal call to an ordinary rank may use only a format outside
this set. A format leaves the set only after every distinct critical
order has passed, and is then available to later calls. Earlier proof
stages depend only on their own data. Thus no ordinary rank is used
to establish itself.

\subsection{Examples of the simultaneous specialization}\label{sec:examples}

\paragraph{Three squares.} In \sect{sec:example} we had $n=10$,
$\lambda=(2,2,2)$, $p=25$, $q=28$, $M=3003$ and $R=2002$.
At order $178$ the $120$ blocks in $H$ give trace rank $3000$.
The $58$ unrestricted blocks lie below the first-image independence
count $69$ and above the second-image filling count $30$. Thus
$\dim U=58\cdot28=1624$ and $\dim DU=N(10,4)=715$, as claimed.
The $360$ cofactors raise the first rank to $1984$, giving $4984$
in all.

At order $179$ we take $f=120$, $v=3$ and $a=56$. The three
moving transverse blocks fill the trace gap. In the first image
one orbit of order $59$ with weights $(0,1,17,55,14,2,22,52,46,13)$
gives $59$ independent spaces of total charge $1652$. Since
$56\ge30$, the second image still fills. Undoing the three
enlargements and adding the cofactors gives charge
$1652-3+360=2009\ge2002$, so \eqref{eq:account} gives
$3003+2002=5005$. Both rank bounds pass by openness to general
products of type $(2,2,2)$.

\paragraph{Two horizontal motions.} For $(n,d,s)=(5,18,14)$ and
$r=128$, a trace with $30$ ordinary blocks and one jet would
leave a deficit of $26$, exceeding the total deficit of $19$.
With $f=30$, $h=2$ and $a=96$ the quaternary test gives trace
rank $30\cdot43+2\cdot14=1318$ in dimension $1330$. The second
image fills at $90$ unrestricted blocks. In degree $17$ we retain
$98$ spaces from the orbit of order $99$ with weights $(0,1,92,79,55)$.
By \eqref{eq:mobile} two of their planes can be put in $H$.
After deducting $14$ dimensions per motion and inserting the
cofactors, the first image has rank at least
$98\cdot57-28+30\cdot14=5978$ in dimension $5985$. Together the
ranks give $1318+5978=7296=128\cdot57$.

\paragraph{More supports than the hyperplane dimension.}
For $(n,d,s)=(6,24,19)$ we have $N=118755$, $q=96$, $p=77$
and $M=20475$. At order $1237$ we take $f=265$, $u=14$,
$a=958$ and $v=h=0$. The trace charge is exactly
$265\cdot77+14\cdot5=20475$. To see that the trace has this rank we use
$(f,u,v,h)=(49,0,8,1)$ in five variables. The quaternary test
with $49$ ordinary blocks, $14$ double points and one jet gives
rank $2917$, and the eight simple powers bring it to $2925$.
The $207$ unrestricted blocks meet both image tests, with
independence count $218$ for the pencil and filling count $195$
for the second image. Thus \eqref{eq:account} gives trace rank
$20475$ at the original cut.

Back in six variables the second image fills at $842$ blocks.
The $14$ prescribed supports exceed the bound in \eqref{eq:mobile}.
In degree $23$ an orbit of order $972$ with weights
$(0,1,792,43,680,349)$ provides $\gcd(972,792)=36$ supports in
one hyperplane. Each character has $97$ to $107$ rows and $96$
independent columns. Reducing the fourteen lengths leaves
$972\cdot96-14\cdot5=93242$ dimensions. The $265\cdot19=5035$
cofactors bring the rank to $98\,277$, three short of capacity,
as required. At order $1238$ the ordinary filling count in degree
$24$ suffices.

When the codimension permits insertion we can accommodate excess
supports without imposing a cyclic action on the first image.
This happens for $(n,d,s)=(11,14,12)$, where the ambient vector
space has dimension 1,961,256, the largest in the final group.
At both orders $f=7497$ ordinary blocks in $H$ contribute
$7497\cdot109=817173$ of the $817190$ trace dimensions, and
$u=h=0$. At the floor $r=16\,208$ we have $v=0$ and $a=8711$.
The projected independence count $9452$ suffices. At the ceiling
$r=16\,209$ the missing $17$ trace dimensions are supplied by
$v=17$ moving transverse blocks. Thus $a=8695$ and $t_1=a+v=8712$.
Just before the last insertion the first image contains
$t_1-1=8711$ blocks, leaving codimension
\[
 1144066-8711\cdot121=90035>14520=120\cdot121 .
\]
Both values of $a$ exceed the second-image filling count $5405$.
The trace calculation eventually uses a cyclic specialization in
eight variables with order $841$ and ten constrained supports.
The full ambient matrix is never formed.

\section{Completion of the classification}\label{sec:coverage}

We can now account for all mixed formats $(n,d,s)$ with
$n\ge5$, $d\ge5$ and $3\le s<d$. For fixed degree and length,
propagation settles every dimension from some point onwards.
Below that point a successful calculation with the common limits
of \sect{sec:derivative} applies to every partition of $d$ into
$s$ parts. We need only the two critical orders, counted once
when the floor and ceiling agree.

For each $5\le d\le500$ and $3\le s<d$ we first ask whether
\eqref{eq:tail} applies already at the step to five variables.
The range $378\le d\le500$ thus overlaps the uniform estimate.
When the test for the step to five variables fails,
\code{first\_tail} gives a threshold $n_0$ such that the result
holds for every $n\ge n_0$. Below $n_0$ the routine \code{core}
works upwards from five, stopping when propagation covers the rest.
Propagation needs a proof in the preceding dimension, but the
projected bounds of \sect{sec:counts}
can establish a new starting point independently. The direct line
calculations in \code{core} have at most $400$ ambient rows.

At each stage the set of formats left over is checked for equality
with the input set of the next stage. Of the $285$ formats left
by the preceding argument, the recursion of \sect{sec:square}
settles $100$. Direct line calculations settle both critical
orders for the five triples
\[
 (5,8,6),\quad (5,8,7),\quad (8,5,3),\quad (5,10,9),\quad (5,11,8).
\]
The last induction therefore treats $180$ formats, with $328$ distinct
critical orders and $581$ states including auxiliary traces. Of these
formats, $22$ smaller ones are included to avoid additional direct
matrix calculations. Table~\ref{tab:finite} isolates the other $158$.
Exactly $29$ of these have integral $N/q$, so that
$29+2\cdot129=287$ critical orders suffice.

\begin{table}[ht]
\centering
\caption{The final group of mixed formats and the sizes of the rank
certificates. The second column counts each triple once. The third
counts it once for each partition of the given length.}\label{tab:finite}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrr@{}}
\toprule
& By format & By partition\\
\midrule
Formats $(n,d,s)$ or pairs $(n,\lambda)$ & $158$ & $458$\\
Orders in the insertion intervals & $9\,574$ & $26\,549$\\
Critical orders & $287$ & $817$\\
Unresolved formats or pairs & $0$ & $0$\\
\midrule
\multicolumn{3}{@{}l}{\emph{Matrix bounds for the verification}}\\
\multicolumn{2}{@{}l}{Cyclic jet certificates} & $90$\\
\multicolumn{2}{@{}l}{Character spaces in those certificates} & $9\,180$\\
\multicolumn{2}{@{}l}{Largest cyclic character block in the jet tests} & $295\times294$\\
\multicolumn{2}{@{}l}{Auxiliary jet test without characters} & $462\times460$\\
\multicolumn{2}{@{}l}{Largest number of rows in any elimination} & $2\,925$\\
\bottomrule
\end{tabular*}
\end{table}

The second row of Table~\ref{tab:finite} counts the orders left
open by the one-family insertion bound alone. With $N=N(n,d)$,
$q=q_n(s)$ and $D=\binom q2$, these form the interval
\[
 \max\{2,1+\lceil(N-D)/q\rceil\}
 \ \le r <\ \lceil(N+D)/q\rceil .
\]
Indeed, independence at $r$ is certified if $N-(r-1)q>D$,
whereas spanning is certified if $rq\ge N+D$. The program checks
both endpoints and membership of the critical orders. The interval
contains between $24$ and $125$ integers in these formats, yet
only the floor and ceiling of $N/q$ are needed. These coincide
in the integral case.

Of the $287$ critical orders, $29$ follow directly from the
projected bounds and $2$ from cyclic certificates in the original
degree. For the others it is the independence argument in the
first image that distinguishes the cases. There are $109$
unrestricted calculations, $68$ cyclic calculations, $49$ uses
of the one-family bound, $21$ stabilizer insertions and $9$
pencil calculations. The count of cyclic jet certificates includes
auxiliary states, and several states can use the same certificate.
The split product calculations in \sect{sec:split}, with $1456$
rows per character, are separate from the jet calculations.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:main}]
All defects in Table~\ref{tab:exception} occur among the cases
settled in \sect{sec:classical} by the differential calculation
and the classical results. These cover $n\le2$, $d\le3$ and
$s\le2$. Theorem~\ref{thm:plane} gives the result for $n=3$.

For $s=d$ these cases and the published four-variable result
start the induction of \sect{sec:split}. Every ordinary rank
invoked there has strictly smaller $n+d$, so the induction gives
the split endpoint in every dimension.

For $3\le s<d$ we start in four variables by Theorem~\ref{thm:four},
and degree four is settled by Theorem~\ref{thm:quartic}.
When $d\ge378$, \eqref{eq:tail} applies at the step from four
to five variables and persists in all higher dimensions. For
each remaining degree, \sect{sec:propagation} gives a starting
dimension for the infinite interval. Below it, the finite
enumeration just given and the induction of \sect{sec:combine}
cover both critical orders. Whenever we used a common limit, a
nonzero minor there gives a nonzero minor for general factors of
the original type. Lemma~\ref{lem:critical} extends these ranks
to every positive order. Subtracting one from the affine
dimensions gives the stated projective dimensions.
\end{proof}

For partitions of a common degree and length one can also prescribe
the multiplicities separately in each summand. The point is to find a single specialization argument
valid for the whole list, since the secant dimensions for the
individual types alone would not determine the dimension of their
join. Here the join is the closure of the union of the spans of
one point from each indicated variety.

\begin{corollary}\label{cor:joins}
Let $\lambda^{(1)},\ldots,\lambda^{(r)}$ be partitions of $d$ of
the same length $s$, with at least two distinct partitions among them.
For $n\ge1$ the join of $X_{\lambda^{(1)}},\ldots,X_{\lambda^{(r)}}$
in $\PP(S^d\C^n)$ has dimension
\[
 \min\{rq_n(s),N(n,d)\}-1 .
\]
\end{corollary}
\begin{proof}
For $n=1$ the join is a point. For $n\ge2$ the differential of
the sum map in Lemma~\ref{lem:critical} takes one tangent of each
prescribed type. At length $s=2$ the distinctness assumption
forces $d\ge4$, and all types admit the common limit of
Proposition~\ref{prop:two}. In the remaining cases $3\le s\le d-2$,
since a partition of length one, of length equal to its degree,
or of length one less than its degree is unique.

In this range the induction must cover \emph{all} lists of types,
since even a mixed list can have a constant sublist. For the
minimum generic rank of \sect{sec:four} it suffices to test the
two critical orders by the interpolation lemma. Indeed any shorter
list extends to the floor and any longer one contains a sublist
of ceiling size.

The binary limits and Theorem~\ref{thm:plane} allow arbitrary lists.
At each cut the ordinary blocks on the trace retain their types,
and Lemma~\ref{lem:cofactor} applies to each in turn. All the other
limits in \sect{sec:derivative} depend only on $d,s$. In particular
$s\le d-2$ puts both collinear image tests of \sect{sec:propagation}
in the single family of $J_s$ spaces in the respective degree.
The actual unrestricted images may belong to different families,
as Lemma~\ref{lem:insert} allows. Thus the induction, including
its chord bounds and Proposition~\ref{prop:finalcut}, is uniform.

It remains to justify the same uniformity at the direct matrix
calculations. A matrix with one fixed partition repeated would
leave the mixed lists untreated. Among the nine direct four-variable
formats in \sect{sec:matrix}, only $(d,s)=(7,3),(9,7),(11,9)$
admit more than one partition. In each case $q$ divides $N$.
For $J_s$ in degree $d$, \code{line\_matrix} with seed $1$ in
\code{LINE\_CERTS} gives the respective ranks $120$, $220$, $364$
at orders $12$, $10$, $13$. The same limiting spaces therefore
work for every list. The remaining line and character calculations
likewise use only the lengths, while the separate quartic, split
and one-square constructions concern lengths with a unique partition.
\end{proof}

\paragraph{Scope of verification.}
The program \code{verify.py} reconstructs the finite witnesses,
checks the integer comparisons and verifies that each step uses
only previously established ranks. Table~\ref{tab:finite} records
the resulting counts. The specialization arguments and the bounds
on unbounded ranges are proved in the text. The program also tests
selected boundary values of those bounds. For Corollary~\ref{cor:joins}
it checks the required common line certificates. Uniformity over
lists of partitions follows from the proof, without enumerating such
lists. No rank upper bound is inferred from a failed computation.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}